\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[textwidth=160mm,textheight=251mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\allowdisplaybreaks
\newcommand{\ind}{\mathbf 1}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathsf H}
\newcommand{\RR}{\mathsf R}
\newcommand{\mc}{\mathcal}
\newcommand{\one}{\mathbf 1}
\title[Incidence schemes, flags and entropy]{Five complementary subspaces realize every projective scheme with all four-subspace configurations fixed up to isomorphism}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{3 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Five complementary subspaces realize every projective scheme with all four-subspace configurations fixed up to isomorphism}}
\begin{document}
\begin{abstract}
Every projective scheme given by finitely many homogeneous equations
over a commutative ring is the scheme of half-dimensional planes
meeting five pairwise complementary subspaces in half their dimension.
As the coefficients vary, every ordered quadruple stays fixed up to
isomorphism. Equivalently one may use common fixed planes of two
matrices conjugate to each other and to their product, all of period
dividing $105$. One pair represents any finite poset diagram of
projective schemes of finite presentation, with morphisms given
by containment. We also study the fibres of rank and entropy tables
of flags. Three flags have rational rank strata over every field,
whereas selected ranks of four complete flags realize every affine
scheme of finite type over the integers modulo projectivities.
For three finite observations, one of them ternary, any finite
simplicial complex occurs as the whole space of laws with one
rational entropy table. Its subcomplexes appear simultaneously as
intersections with coordinate faces. Four flags suffice for exposed copies of all linear rank cones.
Five give exposed copies of all entropy cones and an integer
surjection valid already for finite laws.
\end{abstract}
\maketitle
\section{What all the four-element subconfigurations miss}\label{sec:first}

Let $H_1,\ldots,H_5$ be subspaces of dimension $2d$ in a space of
dimension $4d$, with $H_i\oplus H_j$ the whole space for $i\ne j$.
Consider the intersection of five Schubert conditions
\begin{equation}\label{bal}
 \mathcal{X}(H)=\{Z\in\operatorname{Gr}(2d,4d):
                   \dim(Z\cap H_i)\ge d \text{ for every }i\}.
\end{equation}
Any two conditions force equality in both. Over a ring the spaces
are subbundles of the indicated ranks and the conditions are imposed
by minors of $Z\to\mathcal O^{4d}/H_i$. Throughout, subbundles are
locally direct summands.

\begin{theorem}[Constant four-element subconfigurations]\label{univ}
Every projective scheme given by finitely many homogeneous equations
over a commutative ring occurs as \eqref{bal}. For a family of equations
of given degrees in a fixed list of variables, the following choices
are simultaneous.
\begin{enumerate}
\item Four of the five subbundles are fixed over $\Z$. The fifth is
the graph of a matrix affine linear in the coefficients of the equations.
\item After deletion of \emph{any} one subbundle the ordered quadruple
is isomorphic to a fixed quadruple over $\Z$ after base change.
The isomorphism can be made over the entire coefficient space.
\item The identification with \eqref{bal} commutes with arbitrary
base change. The restriction of the Pl\"ucker bundle is a fixed
positive power of the given hyperplane bundle.
\end{enumerate}
Over fields five is least even without the constancy requirement.
\end{theorem}

Thus one can hold every quadruple fixed up to isomorphism and still
pass from a smooth hypersurface to a multiple hyperplane. The same
construction gives a fixed point theorem.

\begin{theorem}[Two conjugate periodic maps]\label{period}
Every scheme in Theorem~\ref{univ} is the common fixed scheme on
$\operatorname{Gr}(d,2d)$ of two linear transformations $A,B$.
The three matrices $A,B,AB$ are conjugate to the same fixed integral
matrix, whose $105$th power is the identity. One can equally require
$ABC=1$ with all three operators conjugate to that matrix.
\end{theorem}

Universality of quiver Grassmannians goes back to
work including \cite{Rei,Hil,Rin}. The issue in these two theorems
is to fix the entire smaller configurations, with simultaneous integral
changes of basis and prescribed dimension ratios. We first construct
the changes of basis. The parameters will be arbitrary endomorphisms,
with no commutativity condition.

The underlying question throughout is how much geometry survives
a prescribed set of observations. There are two distinct issues.
One is the range of the numerical tables themselves.
Theorems~\ref{main}, \ref{threepure} and \ref{fourpure} locate
thresholds at which the tables retain arbitrary information
inequalities. The other is the space of objects giving one table.
Even in the range where all entropy inequalities follow from
submodularity, this space can have arbitrary finite topology
(Theorem~\ref{lawfiber}). For subspaces we obtain a transition from
affine and torus strata to arbitrary affine equations in passing from
three to four complete flags (Theorems~\ref{cells} and~\ref{affine}).
The construction of Theorem~\ref{univ} will also apply to morphisms,
with no change of the two matrices along a given diagram
(Theorem~\ref{relations}).

\subsection{An integral pair of matrices}
Put $F=\Z\langle s,t\rangle$, the associative ring of polynomials in
two noncommuting letters. Write $\Gamma(M)$ for the graph of $M$.
Here \emph{constant} means defined over $\Z$.

\begin{lemma}\label{integral}
There is a constant matrix $K$ of size $44$ and an affine linear
matrix $D=D(s,t)$ of the same size over $F$ such that
\begin{enumerate}
\item $K,D$ generate $M_{44}(F)$ as a unital ring,
\item $D,K^{-1}D,D^{-1}$ are conjugate to $K$ and $K^{105}=I$,
\item the axes of $F^{44}\oplus F^{44}$ and the graphs of $I,K,D$
are pairwise complementary as right modules. Every ordered deletion
is isomorphic to the corresponding deletion with $D$ replaced by $K^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take the direct sum, for $m=15,21,35$, of the matrices $K_m$ of
multiplication by $x$ on
$L_m=\Z[x]/(\Phi_m)$ in the monomial basis, where $\Phi_m$ is
the cyclotomic polynomial. The ranks are $8,12,24$. All $K_m$,
$K_m-I$ and $K_m+I$ are invertible over $\Z$, by evaluation of
$\Phi_m$ at $0,1,-1$. Squaring or inverting $x$ is a ring
automorphism, so $K^2,K^{-1},K^{-2}$ are integrally conjugate to $K$.

These three polynomials are pairwise comaximal over $\Z$. Indeed
in characteristic $p$ their roots have orders given by removing
the $p$-part of $m$, by the factorization of $x^m-1$ and Frobenius.
These three orders remain distinct for each $p$. Thus no prime
divides any pairwise resultant. The same test shows $x^2-y^2$
is a unit in $L_i\otimes_\Z L_j$ for distinct indices, using $x,y$
for the two variables. Multiplication by it has determinant divisible
by no prime since the squared roots still have distinct orders.

Write $u_i=x^2(x-1)$ in $L_i$, and let $\varphi_i$ extract the last
monomial coefficient. On the three vertices take a directed triangle
with all three edge labels $1$, put $s,t$ on two reverse edges,
and leave the sixth edge absent. On an edge $j\to i$ labelled $b$
put the block $u_i\varphi_j b$ in a matrix $N$, all other blocks
being zero. For a rational expression $p(x,y)$ with the indicated
unit denominators write $[p]$ for its action on these blocks, with
$x$ left multiplication by $K_i$ and $y$ right multiplication by
$K_j$. Thus $[1]=N$. Set
\[
              D=K^2+[x^2-y^2].
\]

In the table the matrix in the first column equals $g(K)+[p]$.
The last column is $\ell=p/(g(x)-g(y))$. Write $q=x^2-y^2$.
\[
\begin{array}{c|c|c|c}
 &g(x)&p(x,y)&\ell(x,y)\\ \hline
 D &x^2&q&1\\
 K^{-1}D & x&q/x&(x+y)/x\\
 (K-I)^{-1}(D-I)&x+1&q/(x-1)&(x+y)/(x-1)\\
 (I-K^{-1})^{-1}(I-D^{-1})&1+1/x&q/(x(x-1)y^2)&
                  -(x+y)/((x-1)y)
\end{array}
\]
Within each row $[\ell]^2=[p][\ell]=0$. In fact the middle
factor of each block product is $\varphi_j$ applied to a combination
of monomials. The powers of $y$ in the first factor lie between
$0$ and $2$ for the first three rows and between $-2$ and $0$
for the last. The $x$-powers in $x^2(x-1)\ell$ are between $1$
and $3$ in the first three rows and between $2$ and $3$ in the last.
The sums of exponents are therefore nonnegative and less than seven,
whereas the degrees of the three polynomials are at least eight.
As $[p]=g(K)[\ell]-[\ell]g(K)$, it follows that
\[
                 g(K)+[p]=(I-[\ell])g(K)(I+[\ell]).
\]
The first row gives $D=(I-N)K^2(I+N)$. Inverting this identity gives
$D^{-1}=K^{-2}+[x^{-2}-y^{-2}]$, since $NK^{-2}N=0$
by the same coefficient test. This justifies the last row.

In particular $D,D-I,D-K$ are units, the last by the second
row. To read the four subspaces left after a deletion, normalize
three of the slopes to $0,\infty,I$. A simultaneous change of
basis acts on the fourth slope by conjugation. Deleting $D$ leaves
a constant configuration. Deleting $K$ or $I$ gives the first or
second row. Deleting the horizontal axis, first subtract $I$ from
the slopes, and normalize the slope $K-I$. This gives the third
row. For deletion of the vertical axis, interchange the axes before
the same operation, giving the fourth row. Applying the inverse
coordinate changes gives each isomorphism with the labels in their
original order.

Finally the three block projectors are integral polynomials in $K$
by comaximality. From $D-K^2$ each individual edge block of $N$ can
be recovered, using the inverse of $x^2-y^2$ above, a polynomial
in the two multiplications. Left and right powers of $K$ now give
all rectangular matrix units times the edge label. Indeed the
successive powers on $u_i$ form an integral basis since $u_i$ is a
unit. The successive covectors $\varphi_j K_j^l$, $0\le l<\deg\Phi_j$,
form a basis by antitriangularity. Composing along the directed
triangle gives all constant matrix units. The two reverse arrows
then give every matrix unit times $s$ or $t$, proving generation.
\end{proof}

\begin{cor}[Maps and subobjects]\label{full}
Over any commutative ring let $S,T$ be endomorphisms of a finite
locally free module $V$. Evaluation of Lemma~\ref{integral} at $S,T$
takes simultaneous intertwiners bijectively to maps of the five
labelled subbundles, understood as ambient linear maps preserving
the labels. The $K,D$-invariant subbundles of $V^{44}$ are precisely
$U^{44}$ for common invariant subbundles $U$ of $S,T$. The statements
hold in families and for nested collections of subbundles.
\end{cor}
\begin{proof}
A map preserving the axes and the graph of the identity is a
repeated map. The remaining two graph conditions say that this
map intertwines $K,D$. It therefore intertwines all constant matrix
units, and consequently is itself the repetition of a map on $V$.
The matrix units times $s,t$ give the two original equations.
The same matrix units split every invariant subbundle as equal
copies of a single submodule. That submodule and its quotient
are locally free by the corresponding decompositions of the
bundle and quotient bundle. Conversely all constructions are
polynomial in $S,T$.
\end{proof}

In particular the integral group ring of the triangle group
$\langle a,b\mid a^{105}=b^{105}=(ab)^{105}=1\rangle$ maps onto
$M_{44}(\Z\langle s,t\rangle)$ under $a\mapsto K$, $b\mapsto K^{-1}D$.
The three conjugacy conditions survive every specialization,
even in characteristics dividing $105$.

\subsection{One rank for all the equations}

\begin{lemma}[Diagrams at half rank]\label{slots}
Let a finite directed diagram of finite free modules over a
commutative ring have prescribed submodule ranks. Its scheme of
subrepresentations with these ranks is the scheme of common invariant
half-rank subbundles for two matrices $S,T$. The first is constant
and the second affine linear in the arrow entries. The construction
commutes with base change.
\end{lemma}
\begin{proof}
Replace parallel arrows if necessary by using a fresh copy of
the source for each arrow, with identity maps in both directions
to the source and with the same prescribed rank. To avoid coincidences
for loops, one can instead give each arrow fresh source and target
copies connected in both directions to the old vertices. Thus there
is at most one arrow per ordered pair. Denote the vertex ranks by
$n_i$ and the prescribed ranks by $r_i$.

Give each vertex $m_i$ consecutive copies of its module, called slots,
where the positive lengths $m_i\ge2$ are distinct. On their sum take
$S$ to shift each string forward to its last slot and then to zero.
Let $T_0$ be the reverse shift. Put $T=T_0+E$, with $E$ taking the
first slot of each source to the last slot of each target by its
arrow. Then
\[
 ES=SE=0,\qquad TST=T_0.
\]
Thus an invariant subbundle for $S,T$ is invariant for $S,T_0,E$.
The projector onto all first slots is $P=I-ST_0$. The operator
$PT_0^j S^jP$ selects the first slots of strings of length greater
than $j$. Consecutive differences isolate each first slot, and
the shifts give all matrix units within a string. The subbundle
therefore consists of a subbundle $U_i$ repeated along each string.
Invariance under $E$ imposes precisely the given arrows. These
splittings work over every test scheme.

Choose $m_i=2B^i$, $i=1,\dots,l$, for $B>\max(1,n_1,\ldots,n_l)$.
If the target total is $r=\sum m_i r_i$, uniqueness of digits in
base $B$ forces all the ranks. Write $n=\sum m_i n_i$. To make the
target half the ambient rank, add two one-dimensional vertices with
lengths $P_0,Q_0$ and one identity arrow from the second to the
first, with no other new arrows. Take
\[
              Q_0=P_0+2r-n,\qquad
              P_0>2n+\max_i m_i+2.
\]
Require total rank $P_0+r=(n+P_0+Q_0)/2$. Choosing both new lines would overshoot the target and choosing
neither would fall short. The arrow forces the first.
If the lengths coincide because $2r=n$, simply omit both new vertices.
The construction and its inverse are natural, so it identifies the
schemes including their nilpotents.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{univ} and~\ref{period}]
Let $X\subseteq\mathbb P^n$ be given by forms of degrees at most
$h$, taking $h\ge2$. For $0\le i\le h$ let $V_i$ be the dual of the
free module of forms of degree $i$. Use the maps $V_i\to V_{i-1}$
dual to multiplication by each variable. Prescribe a line at each
vertex. For each equation of degree $i$ include the corresponding
linear functional from $V_i$ to a free rank-one vertex with prescribed
subbundle zero.

These subrepresentations form $X$. Indeed a line at $V_1$ gives
the point. Locally normalize its $j$th coordinate to one. If the
preceding line is the evaluation line, the values of a generator at
degree $i$ on monomials $x_l m$ are $b_l x(m)$, where $x(m)$ is the
evaluation at the point. Comparing the two expressions on $x_l x_j^{i-1}$
gives $b_l=b_j x_l$. Thus $b_j$ is a unit locally, since a generator of
a line subbundle is unimodular. This forces the evaluation line at every
degree. The additional arrow conditions are the original equations.
All arguments apply over nonreduced bases. The tautological lines
on $X$ are $\mathcal O_X(-i)$.

Apply Lemma~\ref{slots}, obtaining a free module $V$ of rank $2b$
and the two endomorphisms. Apply Corollary~\ref{full}, putting
$d=44b$. In $W=V^{44}$ take $A=K$ and $B=K^{-1}D$ after evaluation.
Their product is $D$. Invariance under $K,D$ is equivalent to being
fixed by $A,B$ since all the pertinent inverses are positive powers.
This proves Theorem~\ref{period}.

Use the two axes and graphs of Lemma~\ref{integral} in $W\oplus W$.
Meeting the axes in dimension at least $d$ forces the plane to be
$U\oplus U'$ with $U,U'$ rank-$d$ subbundles of $W$. In detail,
the two projections have rank at most $d$ by their minors and
at least $d$ in every fibre. A unit minor eliminates the other entries
locally, giving split images, and the plane is their direct sum by
the fibrewise isomorphism criterion. The identity graph forces
$U=U'$. The last two conditions now say $KU,DU\subseteq U$.
These are also the scheme equations, by eliminating the identity
pivots in the maps to the graph quotients. Thus \eqref{bal} gives
the desired scheme. All matrices except $D$ are constant and the
conjugacies were obtained over the free algebra. The universal plane
is a sum of copies of the evaluation lines and trivial bundles, with
at least one positive degree index present. Its dual determinant gives
the asserted polarization. Minimality follows from the four-subspace
argument in Theorem~\ref{planes} below.
\end{proof}

\begin{cor}[Arithmetic of periodic fixed points]\label{arith}
For every finite list of homogeneous integral equations the very same
pair of integral matrices realizes the solutions over all fields and
over all residue rings as common fixed half-rank summands. Over
$\mathbb F_q$ the fixed scheme has the same zeta function as the
projective scheme. The same assertion holds for the intersection
of the five Schubert conditions, although each ordered quadruple is
fixed up to an integral change of basis for all coefficients of the
given format.
\end{cor}
\begin{proof}
Apply the two isomorphisms over $\Z$ to the indicated test rings.
The zeta function is determined by the counts over the finite
extensions. Over local rings the projective coordinates are
unimodular tuples modulo units, as also follows from the chart
calculation.
\end{proof}

\subsection{Maps as containment}

The same two matrices can represent a whole diagram. To state the
result write $F_r$ for the common fixed scheme of $A,B$ on
$\operatorname{Gr}(r,W)$. We now let $r$ vary. In an inclusion
condition on two points of fixed schemes we mean inclusion of the
tautological subbundles, with its usual scheme structure.

\begin{theorem}[Diagrams of projective schemes]\label{relations}
Let $P$ be a finite partially ordered set. Give a projective scheme
$X_i$ of finite presentation over a common ring at every $i\in P$,
and compatible morphisms $f_{ij}:X_i\to X_j$ whenever $i\ge j$.
One pair $A,B$ with the conjugacy and period conditions of
Theorem~\ref{period} admits distinct ranks $r_i$ and isomorphisms
\[
                 X_i\simeq F_{r_i},\qquad
        f_{ij}(x)=y\ \Longleftrightarrow\ U_y\subseteq U_x
                       \quad (i\ge j).
\]
For incomparable indices neither inclusion is possible in any
geometric fibre. Every invariant subbundle of rank $r_i$ contains
a \emph{unique} invariant subbundle of rank $r_j$ for each $j\le i$.
These statements hold functorially. In particular one may prescribe
a finite list of finitely presented closed projective correspondences between given
projective schemes, using a further rank for each correspondence.
\end{theorem}

\begin{proof}
Choose projective embeddings. For every $i$ use the separate
evaluation diagram of the proof of Theorem~\ref{univ} for $X_i$,
starting at degree zero. Use enough degrees for the following
extra conditions. In the product of the two projective spaces the
graph of $f_{ij}$ for $i>j$ is cut out by finitely many bihomogeneous
equations. Indeed it is closed and finitely presented, and one may
take homogeneous equations after the Segre embedding. Here we use
the elementary fact that a finitely presented closed subscheme in
projective space over an affine base has a finite homogeneous
presentation as a projective scheme. On each standard affine chart
choose finitely many generators, homogenize and multiply by a
sufficient power of the chart coordinate to ensure vanishing on
the other charts of the subscheme. Such a power exists by localization
on the finitely many charts.

For the graph introduce the rectangular array of modules
$V_{i,a}\otimes V_{j,b}$ dual to biforms of bidegree $(a,b)$
up to the chosen bounds. Along the axes use the old modules of
positive degree. Use the two sets of contraction arrows, down
to those axes, and the equation arrows to zero subbundles as before.
The degree-zero copies at the two vertices can stay separate.
Use only biforms of positive bidegrees, multiplying by coordinates
if necessary. Given the two evaluation lines each mixed line is
forced. Indeed a tensor of bidegree $(a,b)$ contracting to the
prescribed preceding lines has coefficients on
$x_l x^I y^J$ equal to $c_l x^I y^J$ in local normalized
coordinates. Contracting in $y$ as well shows $c_l=c x_l$,
by taking $x^I$ and all $y$ coordinates of the monomial at the
normalizing indices. Unimodularity makes $c$ a unit. Induction on
$a+b$ proves the assertion, with the biform conditions imposed
scheme-theoretically.

For a lower ideal $L\subset P$ prescribe rank one on the evaluation
vertices of its members and on mixed vertices when \emph{both}
indices belong to $L$. Prescribe zero elsewhere. No contraction
from a selected vertex points to an unselected evaluation vertex.
The resulting scheme is the scheme of consistent tuples on $L$.
In particular for $L=\{j:j\le i\}$ it is $X_i$ by projection to $i$.
Inclusion of these subrepresentations means restriction of tuples,
since inclusion of one line subbundle in another forces equality.
The degree-zero slots detect the indices themselves.

Use the same strings of Lemma~\ref{slots} for all these rank vectors,
omitting the final adjustment to half rank. Distinct vectors give
distinct total ranks. By Corollary~\ref{full} multiplying these ranks
by $44$ realizes all tuples as claimed, preserving and reflecting
inclusion. To include a closed correspondence of finite presentation
in a product, introduce its scheme as a new upper vertex and its
projections as arrows to the two factors. Repeated factors may be
distinguished by copies with their identities to the original factor
when the maps agree, or by separate copies and identity
correspondences when they need not agree.
\end{proof}

For example, a projective family over a projective base becomes the
map sending a common fixed plane to its unique common fixed subplane
of the indicated smaller dimension. Its scheme fibre at a point is
the full incidence scheme of invariant extensions of that subplane.
For a closed relation $R\subset X\times Y$, two planes are related
precisely when a third fixed plane of its assigned dimension contains
both. This also describes the incidence scheme over $X\times Y$.

The use of the entire diagram is important. The ordered quadruples
need not admit compatible changes of basis. If they did, their common
ambient change of basis would preserve \eqref{bal}. We next study
a related loss of information for a different kind of observation,
the table of ranks or entropies of all joins of initial segments.

\section{The image of five flags}
A flag of length $m$ consists of finite random variables $L_0,\ldots,L_m$
with $L_0$ constant and each $L_{i-1}$ a function of $L_i$. For subspaces
take inclusions starting at zero. Write $PQ$ for the joint variable or
sum of subspaces, $P\le Q$ for recoverability or inclusion, and $H$ for
entropy in bits or dimension. Use the differences
\[
 H(P\mid Q)=H(PQ)-H(Q),\quad
 I(P;Q\mid W)=H(P\mid W)-H(P\mid QW).
\]
All flags in a table live on one probability space or in one vector space.
For lengths $\ell=(\ell_1,\ldots,\ell_k)$ a table has entries
$H(L^{1}_{j_1}\cdots L^{k}_{j_k})$ at all points of the box
$\prod_a\{0,\ldots,\ell_a\}$. Denote the sets of such tables by
$\HH[\ell]$ and $\RR[\ell;\F]$. Write $\HH_n$ and $\RR_n(\F)$
for unrestricted set functions $S\mapsto H(X_S)$, $S\subseteq[n]$,
where $X_S=\bigvee_{i\in S}X_i$ and $H(X_\emptyset)=0$. For any of
these models let $K(\cdot)$ mean the closed conic hull.

\begin{theorem}[Five flags]\label{main}
Put $N=n2^{n-1}$ and $\ell=(n,n,N,N,1)$, $n\ge1$.
There is an integer matrix $T$ such that, for every field $\F$,
\[
 T\HH[\ell]=\HH_n,\qquad T\RR[\ell;\F]=\RR_n(\F).
\]
These equalities also hold with $K$ applied on both sides before
mapping. On the closed cones the same nonnegative integer matrix $E$
is a section in all models, with $TE=1$ on normalized set functions.
In each case $E$ maps the unrestricted closed cone onto an exposed
face of the flag cone. For ranks the section works on finite
realizations as well.
\end{theorem}

For linear ranks the fifth reading can be recovered from four by
intersection. Theorems~\ref{threepure}, \ref{fourpure} and
\ref{murphy} give the sharp rank and singularity thresholds.
Theorems~\ref{wild} and~\ref{planes} distinguish classification up to isomorphism
from the geometry of a rank stratum. For finite random variables
Theorem~\ref{latin} describes all laws on the exposed face.

There are two issues. To read arbitrary entropies it suffices to assign
a block of consecutive positions to each set and use two opposing flags
to select a block. An arbitrary table on the resulting box need have no
consistency between repeated positions. The reverse inclusion must correct
all such tables by a single linear rule. Our correction charges observable
conditional mutual informations and vanishes on the constructed tables.

\begin{theorem}[Sparse inequalities]\label{sparse}
Let $\mc S$ be a list of nonempty sets in $[n]$, and
$N=\sum_{S\in\mc S}|S|$. There are linear statistics $h_S$ and
$e\ge0$ on the box $(n,n,N,N,1)$, using $O(n+N)$ entries in all,
such that
\[
 \sum_{S\in\mc S} c_S H(X_S)\ge0
 \quad\Longleftrightarrow\quad
 \sum_{S\in\mc S} c_S h_S + 2\|c\|_1 e\ge0
\]
in the sense of universal validity in the corresponding models.
This holds for entropy and separately for ranks over each field.
All the statistics annihilate sums of univariate functions of the five
indices.
\end{theorem}

The two-chain case has an elementary description. For a normalized
increasing submodular array $f(i,j)$ take a shared independent variable
at steps $i,j$ of the two flags of entropy
$f(i-1,j)+f(i,j-1)-f(i,j)-f(i-1,j-1)$, for each $i,j\ge1$.
Add private variables for the increments on the two opposite far
edges. Telescoping recovers $f$. Integer dimensions give the rank
version. This is the rectangle case of the lattice theory of
Harremo\"es \cite{Har}. Our construction uses the distinction between
a single interval and compatible readings of many intervals. We use conditional
copies as in the method of Zhang and Yeung \cite{ZY} and a modular
subtraction related to balancing \cite{Chan}. We give the arguments
because the conclusions about finite laws and arbitrary fields require
different steps.

\section{Reading an interval twice}

Write the two pairs of flags in opposite orders as
$A_1\le\cdots\le A_n$, $B_1\ge\cdots\ge B_n$ and
$C_1\le\cdots\le C_N$, $D_1\ge\cdots\ge D_N$.
The fifth reading is $Y$. Put $U_i=A_iB_i$ and $V_*=C_ND_1$.
Write the sets successively as words, each in any fixed order. If
$S=(s_1,\ldots,s_m)$ starts at position $l$, set
\[
 V_{S,0}=0,\qquad V_{S,j}=C_{l+j-1}D_l\ (1\le j\le m),
 \qquad V_S=V_{S,m}.
\]
Here $0$ denotes a trivial reading. In particular the $V_{S,j}$
increase. Use
\begin{align}
 h_S&= I(Y;V_S),\qquad d_i=I(U_i;V_*\mid Y),\nonumber\\
 a_{S,j}&=I(Y;U_{s_j}\mid V_S),&
 b_{S,j}&=I(Y;V_{S,j}\mid U_{s_j} V_{S,j-1}),\label{tests}\\
 e&=\sum_i d_i+\sum_{S,j}(a_{S,j}+b_{S,j}).\nonumber
\end{align}
Every join here is a coordinatewise maximum. In each mutual information
the two arguments concern disjoint groups of flags, proving the last
assertion of Theorem~\ref{sparse}.

\begin{lemma}[Realization]\label{read}
Given any $X_1,\ldots,X_n$ one can achieve $h_S=H(X_S)$ and $e=0$.
For ranks, and in the closed entropy cone, this can be done by a
nonnegative integer matrix on the original full table.
\end{lemma}
\begin{proof}
Set $Y=X_{[n]}$. The first word is $1,\ldots,n$ and the second the
concatenated list. For each occurrence of $i$ embed the alphabet of
$X_i$ into a finite cyclic group and use an independent uniform $K$
on that group, independent also of $Y$. The increasing flag observes
the prefix of the $K$'s, the decreasing flag the suffix of the
$K+X_i$'s. At a position read twice we see $X_i$ and independent
noise. At a position read once we see independent noise alone.
Conditionally on the full input the noise has fixed product law.
Thus the reading of any interval recovers precisely its indicated
variables up to independent noise. The two words are independent given
$Y$. The whole block determines its letters, and given the previous
block prefix and the current letter the new reading adds only noise
about $Y$. These facts give \eqref{tests} with zero defect.

For subspaces give each occurrence a private direct summand of
dimension $H(X_i)$ and take as the two readings that summand and the
graph of an isomorphism from it to $X_i$. Projecting onto the private
summands gives the rank formula
\begin{equation}\label{section}
 (Ef)(J)=\sum_{\text{occurrences touched at }J} f(\{i\}) + f(S_J),
\end{equation}
where $S_J$ is the set of doubly read letters, replaced by $[n]$
when $Y$ is included. A position is touched if it is read at least once.
The kernel in the original space is the sum of the indicated $X_i$.
Substitution gives the asserted identities, formally for every normalized
$f$.

For finite laws the first sum has log group orders in place of the
singleton entropies. Take $r$ independent copies and restrict to the event
that each individual word has probability at least
$2^{-r(H(X_i)+\epsilon)}$ under its marginal. The event has probability
tending to one, by the law of large numbers. Each support fits a group
of order $\lceil 2^{r(H(X_i)+\epsilon)}\rceil$. Every joint entropy
changes by $o(r)$ under restriction, by conditioning on the event
indicator and bounding entropy on its complement by $O(r)$.
Divide by $r$ and let $\epsilon$ decrease to zero. This proves
\eqref{section} in the closed cone, hence on all of $K(\HH_n)$ by
linearity and continuity.
\end{proof}

\section{An inverse estimate uniform in the alphabets}

\begin{lemma}[Removing private randomness]\label{private}
Suppose $R_1,\ldots,R_n$ are conditionally independent given $Z$.
Then
\[
 q_S=I(Z;R_S)=H(R_S)-\sum_{i\in S}H(R_i\mid Z)
\]
belongs to $K(\HH_n)$. For subspaces satisfying the same conditional
additivity, $q$ belongs to $\RR_n(\F)$.
\end{lemma}
\begin{proof}
For subspaces the images in the quotient by $Z$ form a direct sum.
Thus $R_S\cap Z=\sum_{i\in S}(R_i\cap Z)$, as required.

For random variables take $r$ independent copies. Write
$t_i=H(R_i\mid Z)$ and assign each possible word $R_i^r$ independently
to one of $M_i=\max(1,\lfloor2^{r(t_i-2\epsilon)}\rfloor)$ bins
uniformly. For some deterministic assignments, the vector of bin
indices $B$ satisfies
\[
 H(B\mid Z^r)\ge\sum_i\log_2 M_i-o(r).
\]
Indeed for $M_i>1$ discard conditional atoms of mass exceeding
$2^{-r(t_i-\epsilon)}$. Averaged over $Z^r$ the discarded mass
tends to zero by the law of large numbers applied to the conditional
self-information. For each conditioning word the expected sum of
squared deviations of retained bin masses from their common mean
is bounded by the sum of the squared retained atom masses, at most
$2^{-r(t_i-\epsilon)}$. Cauchy--Schwarz bounds the expected sum of
absolute deviations by $2^{-r\epsilon/2}$. Restoring the atoms costs
at most twice the discarded mass in distance from uniform.
Choose assignments with vanishing mean distance for all $i$.
Coupling to a uniform index with mismatch probability $\delta$ costs
at most $1+\delta\log_2 M_i$ bits by revealing the mismatch indicator.
Conditional independence now gives the displayed estimate.

Since $B_S$ is a function of $R_S^r$ and $B_{S^c}$ is independent
of $(R_S^r,B_S)$ given $Z^r$,
\[
 0\le I(R_S^r;B_{S^c}\mid B_S)
 \le H(B_{S^c})-H(B_{S^c}\mid Z^r)=o(r).
\]
Consequently $r^{-1}H(R_S^r\mid B)$ differs from
$H(R_S)-r^{-1}\sum_{i\in S}\log_2 M_i$ by $o(1)$, simultaneously
for all $S$. Each conditional table is a convex combination of
ordinary entropy tables. Let $r$ tend to infinity and then
$\epsilon$ to zero.
\end{proof}

\begin{theorem}[Simultaneous consistency]\label{paste}
For every input table there is one $q\in K(\HH_n)$, respectively
$q\in\RR_n(\F)$, such that for every listed set
\begin{equation}\label{bound}
 -\sum_j b_{S,j}\ \le\ q_S-h_S\
 \le\ \sum_j a_{S,j}+2\sum_{i\in S}d_i .
\end{equation}
For finite laws, if all singletons occur and $e=0$, one can take
$q$ to be the entropy table of deterministic functions of $Y$.
\end{theorem}
\begin{proof}
Take $Z=YV_*$. Conditional on $Z$ draw the $R_i$ independently
with the respective conditional laws of $U_i$ given $Z$. For ranks
take $R_i=(U_i\cap Z)\oplus P_i$ where the $P_i$ are independent
new summands of dimensions $H(U_i\mid Z)$. This preserves every
joint reading of one $U_i$ with quantities in $Z$ and gives conditional
additivity. Take $q$ from Lemma~\ref{private}.

For fixed $S$ abbreviate $V_{S,j}$ by $V_j$ and $V_S$ by $V$.
For $i=s_j$ the chain rule gives
\[
 I(Y;V_j\mid V_{j-1})
 \le I(R_i;V_j\mid V_{j-1})+b_{S,j}
 \le I(R_S;V_j\mid V_{j-1})+b_{S,j}.
\]
Summation gives $h_S\le I(R_S;V)+\sum_j b_{S,j}$, which proves the
lower bound since $V\le Z$. For every $W\le Z$ we have
\[
 I(Z;R_S\mid W)\le\sum_{i\in S} I(Z;R_i\mid W)
\]
by subadditivity at $W$ and additivity at $Z$. With $W=Y$ this
bounds $I(V_*;R_S\mid Y)$ by $\sum_{i\in S} d_i$. With $W=V$ it
bounds $I(Z;R_S\mid V)$ by $\sum_j a_{S,j}+\sum_{i\in S}d_i$, since
$I(V_*;R_i\mid YV)\le d_i$. Combine these estimates in
\[
 q_S=I(R_S;V)+I(Z;R_S\mid V)
 \le h_S+I(V_*;R_S\mid Y)+I(Z;R_S\mid V).
\]

Suppose now that $e=0$ for finite laws. Since $d_i=0$, the $R_i$
are conditionally independent given $Y$ and $q_S=I(Y;R_S)$.
For $V=V_{\{i\}}$ each pair among $Y,V,R_i$ is independent given
the third, by the three tests. Hence the probability vector
$W_i=\Pr(R_i\in\cdot\mid Y)$ equals $\Pr(R_i\in\cdot\mid V)$ almost
surely. It is also a function of $R_i$, since given $R_i$ these two
equal vectors are independent. The conditional law of $R_S$ given
$Y$ is the product of the $W_i$ for $i\in S$. Thus
$I(Y;R_S)=H(W_S)$.
\end{proof}

Conditioning the copies on the whole of $Z$ matters. For instance
let $Y$ contain two independent uniform $m$-bit words. Let $U=V$
record a fair independent index and the selected word. Then
$I(U;V\mid Y)=1$, yet replacing $U$ by a fresh draw given $Y$ raises
$I(Y;U\mid V)$ from zero to $m/2$. An estimate based on this
replacement alone cannot be uniform.

\begin{proof}[Proof of Theorem~\ref{sparse}]
Apply the original inequality to $q$ and use \eqref{bound}.
Lemma~\ref{read} proves the converse. Each test uses at most four
entries and there are $n+2N$ tests.
\end{proof}

\section{A single integer map on finite tables}

For $\emptyset\ne A\subseteq[n]$ let $p_A(S)=\one_{\{S\cap A\ne\emptyset\}}$.
A common random variable of entropy $t$ attached to the indices of $A$
realizes $t p_A$ for every $t\ge0$. Indeed the entropy on a sufficiently
large simplex takes every intermediate value. A common subspace realizes
$t p_A$ for every nonnegative integer $t$.
\begin{lemma}\label{coeff}
Every normalized table $u$ has a unique expansion $\sum_A t_Ap_A$.
The coefficients are integral for integer $u$ and satisfy
$|t_A|\le 2^{|A|}\|u\|_\infty$.
\end{lemma}
\begin{proof}
Invert $\sum_{\emptyset\ne A\subseteq B}t_A=u([n])-u([n]\setminus B)$
on the Boolean lattice. For $A\ne\emptyset$ the constant term cancels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Use every nonempty set once. Set $h_\emptyset=0$ and define
\begin{equation}\label{map}
 (Tf)(S)=h_S+(2^{n+1}+1)e\,(2^n-2^{n-|S|})
\end{equation}
for an input table $f$. The last parenthesis is $\sum_A p_A(S)$.
By Lemma~\ref{read} we have all the desired lifts. Theorem~\ref{paste}
and Lemma~\ref{coeff} imply that every coefficient of $Tf-q$ in this
basis is at least $e$. In the rank case they are integers, so direct
sums finish the proof on finite tables. For entropy the case $e=0$
follows from the singleton assertion.

If $e>0$, approximate $q$ within $e/2^{n+1}$ in sup norm by a
single finite entropy table $q'$. To see that this is possible,
finite entropy tables add by independent products. To approximate
$\lambda H(X_S)$, take $r$ independent copies, jointly activate them
with probability $\lambda/r$ independently, and include the activation
indicator at each coordinate, using a constant when inactive. For
nonempty $S$ the error is the binary entropy of $\lambda/r$. This
proves the approximation for the entire closed conic hull.
Every coefficient of $Tf-q'$ is now positive. Independent common
variables realize the difference, giving a single finite realization
of $Tf$. Finally continuity gives inclusion for the closed cones in
one direction, and the section \eqref{section} gives the other.
The face assertion follows from Theorem~\ref{face} below, since
the second word contains every nonempty subset as an interval.
\end{proof}

\section{The whole cone as an exposed face}

In fact one supporting hyperplane isolates a copy of the unrestricted
cone. This gives a different economy in the lengths of the flags.
Let $w^1,w^2$ be two words in $[n]$, both containing every letter.
For a word $w$, let $s(I)$ be the set of letters of an interval $I$,
allowing the empty interval. Assume
\begin{equation}\label{cover}
 \{s(I)\cup s(J): I\subseteq w^1,\ J\subseteq w^2
                 \text{ intervals}\}=2^{[n]} .
\end{equation}
Write $m_a$ for the two lengths and $\ell'=(m_1,m_1,m_2,m_2,1)$.
Use \eqref{section} with these words.

\begin{theorem}[An exposed copy]\label{face}
Under \eqref{cover}, $E$ identifies the unrestricted closed entropy
cone with an exposed face of $K(\HH[\ell'])$. The same equation
exposes the corresponding rank face over every field. The inverse
on the face uses four entries per set. One may take both word lengths
at most $n+\lceil n/2\rceil 2^{\lceil n/2\rceil-1}$.
\end{theorem}
\begin{proof}
Use the two halves of $[n]$, of sizes differing by at most one.
In each word concatenate the nonempty subsets of its half and
adjoin one copy of each missing letter. This proves the length assertion.

Here are all the zero conditions defining the face. They are
nonnegative linear forms, so their sum is one supporting functional.
Within either word of length $m$ write $P_i$ for the prefix reading,
$Q_i$ for the suffix reading, $P_0=Q_{m+1}=0$, $B=P_m Q_1$,
$G_i=P_iQ_{i+1}$, and $L_{ab}=P_bQ_a$ for $a\le b$. Impose
\begin{align}
 I(Y;G_i)=I(P_i;Q_{i+1}\mid Y)=H(B\mid G_iY)&=0
                    &&(0\le i\le m),\label{cut}\\
 I(P_i;Q_i\mid P_{i-1})&=0 &&(1\le i\le m).\label{tick}
\end{align}
Distinguish the two full readings by $B^1,B^2$ and impose
\[
 I(B^1;B^2\mid Y)=H(Y\mid B^1)=0.
\]
For each occurrence at $b$ in either word, let $D$ be any singleton
reading of its letter in the other word. Require
\begin{equation}\label{grow}
 I(Y;L_{ab}\mid D L_{a,b-1})=0\qquad(1\le a\le b),
\end{equation}
with $L_{a,a-1}=0$. In particular two opposite singleton readings
of the same letter each render the other redundant about $Y$.
Formula \eqref{section} satisfies all the conditions. In \eqref{tick}
a second reading of a letter already touched in $Q_i$ reveals
the singleton value $f(\{w_i\})$, equal to the increment of $P_i$.

We prove necessity of the formula. Work with a table on the face.
We may reason with conditional mutual informations on an extended
polymatroid as follows. In the first word select one singleton reading
$U_i$ per letter and make copies $R_i$ as in Theorem~\ref{paste},
using $Z=YB^2$. Include all original and copied variables. For a
closed cone point apply the construction to each constituent of
approximating conic combinations and take a subsequential limit of
the enlarged tables. Every new singleton is bounded by the original
top entry and there are finitely many variables. Thus the limit exists
along a subsequence, retains all copy identities, and
$q_S=I(YB^2;R_S)$ lies in the appropriate closed cone by
Lemma~\ref{private}. This argument avoids any assumption of finite
realizability on the limiting face.

The copies are conditionally independent given $Y$ and
\begin{equation}\label{fresh}
 I(R_{[n]};B^1B^2\mid Y)=0,\qquad q_S=I(Y;R_S).
\end{equation}
Indeed $I(R_i;B^2\mid Y)=I(U_i;B^2\mid Y)=0$, and conditional
additivity at $Z$ implies the same additivity at $Y$ and the joint
vanishing with $B^2$ by subadditivity. The construction makes the
copies independent of $B^1$ given $Z$.

For every second-word singleton $D$ of letter $i$ we have
$I(Y;D\mid R_i)=I(Y;R_i\mid D)=0$ by preservation of the pair
and \eqref{grow}. These two equalities also hold for every first-word
singleton $D'$ of that letter. Indeed
\[
 I(Y;D'\mid R_i)\le I(Y;D\mid R_i)+I(Y;D'\mid D,R_i)
 \le I(Y;D'\mid D)+I(R_i;D'\mid Y,D)=0,
\]
and interchanging $D'$ and $R_i$ proves the converse using
$I(R_i;D'\mid Y,D)=0$ again.

Take one box reading in each word without $Y$, denoted by $L^1,L^2$.
Let $S$ be the union of their doubly read letters. For each $i\in S$
some singleton $D$ of that letter is contained in $L=L^1L^2$.
Thus
\[
 I(Y;R_i\mid L)\le I(Y;R_i\mid D)+I(L;R_i\mid Y,D)=0 .
\]
By conditional additivity given $Y,L$ from \eqref{fresh}, this gives
$I(Y;R_S\mid L)=0$. In the other direction consider a step $L_{ab}$
of either interval, with $W=L_{a,b-1}$ and letter $i=w_b$.
For an opposite singleton $D$ of letter $i$,
\begin{align*}
 I(Y;L_{ab}\mid WR_S)
 &\le I(Y;D\mid WR_S)+I(Y;L_{ab}\mid WDR_S)\\
 &\le I(Y;D\mid R_i)+I(D;W R_{S\setminus\{i\}}\mid Y,R_i)\\
 &\quad+ I(Y;L_{ab}\mid WD)+I(L_{ab};R_S\mid Y,WD)=0 .
\end{align*}
Here \eqref{fresh}, independence of the words given $Y$, and
\eqref{grow} kill the terms. Summing shows $I(Y;L^a\mid R_S)=0$.
A reading with a gap is contained in some $G_i$, so the same conclusion
follows from \eqref{cut} and \eqref{fresh}. The words remain independent
given $Y,R_S$. Hence $I(Y;L\mid R_S)=0$ and we have proved
\begin{equation}\label{faceinv}
 I(Y;L)=I(Y;R_S)=q_S .
\end{equation}
Taking the whole first word gives $H(Y)=q_{[n]}$.

It remains to recover the noise dimensions, since the face assertion
concerns every box entry. By \eqref{cut} the conditional entropies of
$P_i,Q_{i+1}$ given $Y$ sum to $H(B\mid Y)$, and equal their
unconditional entropies. Moreover
\[
 H(P_i\mid P_{i-1})=H(P_i\mid P_{i-1}Q_i)
 =I(Y;P_i\mid P_{i-1}Q_i)=I(Y;L_{ii})=q_{\{w_i\}}
\]
by \eqref{tick}, \eqref{cut} at $i-1$ and \eqref{faceinv}.
This also determines every suffix increment. A reading with a gap
has additive conditional entropy by \eqref{cut}. A reading with
overlap contains a full cut and hence has conditional entropy
$H(B\mid Y)$. The two words add conditionally. Together with
\eqref{faceinv} this is precisely \eqref{section}, including entries
observing $Y$. Finally \eqref{cover} makes \eqref{faceinv} an inverse.
\end{proof}

\begin{cor}[Size of the interval representation]\label{size}
The exponent $1/2$ for the maximum word length in Theorem~\ref{face}
is optimal among pairs satisfying \eqref{cover}.
\end{cor}
\begin{proof}
With fixed left end the letter set changes at most $n$ times.
Thus $(1+nm_1)(1+nm_2)\ge 2^n$.
\end{proof}

\section{The finite laws on the exposed face}
\begin{theorem}[Latin squares on the cuts]\label{latin}
The finite entropy tables on the face of Theorem~\ref{face}
are precisely $Ef$ for finite laws whose \emph{individual} letters
are uniform on their supports. Their joint law is arbitrary subject
to these marginals. Up to relabelling and reversible recoding of the
flag readings, all realizations have the following form.
\begin{enumerate}
\item Use the full tuple of letters as $Y$. Choose one independent
uniform symbol per position in each word, independent of $Y$ and
with alphabet size that of its letter. These are the prefix symbols.
\item Generate suffix symbols from right to left. At position $i$
use a Latin square, allowed to depend on the preceding prefix symbols
and the following suffix symbols. The entry at the current prefix
symbol and current suffix symbol must equal the letter at position $i$.
\end{enumerate}
\end{theorem}
\begin{proof}
The local Latin square is the familiar equality phenomenon for
two independent readings that jointly determine a third
\cite{Sh}. We derive the compatibility across the entire two-word
system. Given an input on the face, let $L,D$ be singleton readings of
opposite words for a letter $a$. Each pair among $Y,L,D$ is
independent given the third by \eqref{grow} and conditional independence
of the words. As in Theorem~\ref{paste} the probability vector
$X_a=\Pr(L\in\cdot\mid Y)$ is a function of $Y,L,D$, separately.
It is the maximal common function of $Y$ and $L$, since every such
function is constant on the conditional support of $L$ given $Y$.
The same holds for $D$, since every common function of $Y,D$
is measurable with respect to $L$ by $I(Y;D\mid L)=0$. Thus one
$X_a$ works simultaneously at every occurrence. We have
$H(X_a)=I(Y;L)$. Moreover $X_a$ is equivalent to the corresponding
function of $Y$ obtained from $R_a$ in Theorem~\ref{face}, since
the conditional probability vector is unchanged by the copy.
By conditional independence of the copies, $I(Y;R_S)=H(X_S)$.
In particular $H(X_{[n]})=H(Y)$, proving equivalence of the tuple
and $Y$.

Fix a position $i$ of letter $a$ and put $G=P_{i-1}Q_{i+1}$.
Conditional on $G$, write $p,q$ for the children in the two flag
steps to $P_i,Q_i$. They are independent by \eqref{tick}, since
$Q_{i+1}\le Q_i$. Each is independent of $Y$ given $G$ by
\eqref{cut} at the neighboring cuts. Thus $X_a$ is independent
of $(G,p)$ and of $(G,q)$. It is a function of $(G,p,q)$.
The increment calculation in Theorem~\ref{face} gives
$H(p\mid G)=H(q\mid G)=H(X_a)$. Consequently
$H(p\mid G,q,X_a)=H(q\mid G,p,X_a)=0$.

For each positive context $G=g$ every supported pair of children
is possible by independence. If $(p,q)$ gives the letter $x$ then
\[
 \Pr(p\mid g)=\Pr(x\mid g,q)=\Pr(X_a=x)
             =\Pr(x\mid g,p)=\Pr(q\mid g).
\]
The equalities hold for every supported pair. All three alphabets
are uniform of the same size, with a Latin square at this context.
By \eqref{tick} the conditional support and probabilities of the
prefix child depend only on the prefix parent. The suffix child
likewise depends only on its suffix parent, since
$I(Q_i;P_i\mid Q_{i+1})=0$ by \eqref{section}.
Relabel the children separately at each parent. The full prefixes
therefore have the claimed product law, also jointly with $Y$ by
independence of the words given $Y$. The Latin squares recover the
suffix children successively.

Conversely the stated rule exchanges the prefix child for the suffix
child bijectively at each successive cut for fixed $Y$. Hence every
cut consists of independent uniform symbols independent of $Y$.
A reading with a gap is a sublist of a cut. An interval reading is
equivalent to a cut and the letters in the overlap by successive
application of the Latin squares in either direction. Cuts from
different words are independent given $Y$. This proves the whole
formula \eqref{section}.
\end{proof}

\section{Every finite complex is a fibre of three entropy readings}
\label{sec:law}

Three flags have a polyhedral closed entropy cone. Even when each flag
has just one nonconstant reading, the geometry above a single point
of this cone is unrestricted in the following sense.

Fix three maps $X,Y,Z$ on a finite set $\Omega$. Vary the probability
law $\pi$ on $\Omega$ and write $h(\pi)$ for the seven joint entropies
of the nonempty sublists, in bits. We use the ordinary simplex topology
on the laws. The maps are labelled and no quotient is taken.

\begin{theorem}[A single rational entropy table]\label{lawfiber}
For every finite simplicial complex there are three maps and a
rational vector $h$ such that
\[
          \{\pi\in\Delta(\Omega): h(\pi)=h\}
\]
is homeomorphic to its geometric realization. The simplex here is
closed. More generally one can prescribe any compact set defined by
finitely many polynomial equations and weak inequalities over $\mathbb Q$.

The joint map is injective, every pair of maps is onto the product
of its ranges, and at most two points lie over each value of $(X,Y)$.
The cells with two points form a matching between the two ranges.
The table imposes pairwise independence and makes $Z$ uniform.
\end{theorem}

Theorem~\ref{lawternary} below also allows a fixed three-element
alphabet for $Z$. A related assertion describes the arithmetic before the entropy
levels are fixed. A positive law means positive on every point of
the specified $\Omega$. Equivalently we prescribe the support of
a three-way table, allowing structural zeros outside it.

\begin{theorem}[Three pairwise independent variables]\label{lawarith}
Every set defined by a finite list of polynomial equations and
strict inequalities over $\mathbb Q$ is in rational bijection,
with rational inverse, with the \emph{whole} set of positive laws
on some $\Omega$ for which $X,Y,Z$ are pairwise independent. The
maps have the same support properties as in Theorem~\ref{lawfiber}. Every
such law makes $Z$ uniform. The formulas have no poles on the
indicated sets and work over every ordered field. At each solution
the local scheme of the equations is preserved, using the usual
polynomial marginal equations for independence.
\end{theorem}

For the unrestricted three-variable model see
\cite[Example~1, Lemma~7 and Theorem~10]{BPS}. It has a toric
description in M\"obius coordinates. Here we cut by a prescribed
support in the original probability coordinates. When all three
one-variable marginal laws are given, the pairwise independence
equations become linear. We will even prescribe all seven
\emph{entropies} while retaining the topological freedom above.

\subsection{A support for arithmetic}

Take a power of two $r\ge4$, to be chosen large enough, and index
groups of rows and columns by $\Z/r\Z$. The rows are the values
of $X$, the columns those of $Y$. At a cell with group indices
$a,b$ the allowed values of $Z$ are of the form
\[
                            (a+b,\sigma),\qquad \sigma\in\{-1,1\}.
\]
Specify either one sign or both at each cell. Use as $\Omega$
the set of all allowed triples. Outside the zeroth groups take
two rows per group and two columns per group. In every block with
$a,b\ne0$ use the fixed signs
\[
                         D=\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Call the zeroth row and column groups the main groups.

Under a positive pairwise independent law both group indices are
uniform. Indeed, condition on any row. By independence of $X,Y$
the first coordinate of $Z$ then has the shifted column group
distribution. By independence of $X,Z$ all shifts coincide.
Interchange rows and columns. In each block the conditional mean
of the sign in any row, averaged with the column probabilities
within that group, is the mean given the group sum $a+b$. The
column statement is identical. The two opposite rows of a $D$
block therefore force this mean to vanish. Every group sum occurs
in such a block. Hence $Z$ is uniform, and the $D$ blocks force
each nonmain group to split equally.

The same deductions hold for nonnegative laws if $Z$ is required
to be uniform. For the group distributions a single positive row
and a single positive column now suffice. In a $D$ block one
positive row forces equal column probabilities and conversely.
Equations at an individual row or column in the main block are
needed only when that row or column has positive mass.

Write $p,q$ for the conditional probability vectors in the main
groups. In block $(0,b)$ for $b\ne0$ choose a sign vector $u$
and use the two columns $u,-u$. This imposes just $u^Tp=0$.
Blocks $(a,0)$ analogously test $q$. We can thus prescribe any
finite list of these tests by increasing $r$ and repeating tests
in unused blocks.

Arrange both main groups in pairs. The vector with signs $(1,-1)$
in each pair and its modifications reversing one pair at a time
force equality within every pair. We write $p_i$ for the mass of
\emph{each} member of row pair $i$, and similarly $q_j$.
Using $(1,1)$ on selected pairs, $(-1,-1)$ on others and
$(1,-1)$ elsewhere gives arbitrary equalities of disjoint sums
of the $p_i$, and separately of the $q_j$. Repetitions can be
handled by new pairs tied to old ones by equality. Choose one
reference pair of weight $P$ on the row side and one of weight
$Q$ on the column side. We use ratios to $P,Q$ as scalar entries.
The two normalizations determine the references uniquely from
these ratios. We shall ensure $P,Q>0$ also when zeros are allowed.

It remains to describe the main block. Use $D$ on all pairs of
pairs except for the following mutually disjoint arrangements.
One arrangement has three row pairs and three column pairs with
weights
\[
         (xP,xP,zP),\qquad(Q,Q,yQ).
\]
Use the array of two-by-two blocks
\[
 \begin{pmatrix}
   F_- & D & J\\
   D & F_+ & -J\\
   J & -J & D
 \end{pmatrix},
 \qquad
 J=\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
 F_\pm=\begin{pmatrix}*&\pm1\\\pm1&*\end{pmatrix}.
\]
A star permits both signs. The row equations on the first two pairs
give conditional means $1-2y$ at the stars of $F_-$ and $2y-1$
at those of $F_+$. The corresponding column equations give
\[
                                z=xy .
\]
Indeed the first column has signed sum $-2xyP+2zP$. The last
pair of rows and of columns balances identically. Thus this array
imposes multiplication, with $0<y<1$ for positive laws. If
$0\le y\le1$ is imposed separately the same formulas work for
nonnegative laws. When $x=0$ the columns force $z=0$ and the stars
have zero mass. In all cases the two atom masses at a star are the
product cell mass times $y$ and $1-y$ in the indicated order.

Conversely these rules construct the unique law from the scalar
entries. Take independent $X,Y$ with the indicated marginals, then
the prescribed signs or the indicated split. The zero signed means
give both other independences by uniformity of the group indices.
Every pair projection is onto. For instance each main row sees both
signs in every nonmain column group and also in the main block,
where it has an untouched $D$ block. One may always add spare
pairs tied to the reference for this purpose. Every nonmain row
sees both signs in the main column group since the test vectors
have both signs. To guarantee this even for inconsistent equations,
include a spare pair with opposite signs in each sum test. The
same argument applies to columns.

\subsection{Arithmetic and the equations of the law}

\begin{proof}[Proof of Theorem~\ref{lawarith}]
Keep all arithmetic values on the row side. To copy a value $y$
in $(0,1)$ to the column side impose the array for $1\cdot y=y$,
tying its output to the row value. A column value can be reused
by linear equalities. For an unrestricted positive product $z=xy$
use a new column value $t$ and impose
\[
                      (1+y)t=y,\qquad (x+z)t=z .
\]
These equations have the unique solution $t=y/(1+y)$ and $z=xy$.
They require just two arrays and linear equations.

To represent an arbitrary real unknown $w$, use positive values
$u,v$ with $w=u-v$ and impose
\[
                        v+2uv=1+u^2+v^2 .
\]
Thus $v=1+w^2$ and $u=1+w^2+w$. Both are positive. Carry pairs
of positive values for differences through additions and products.
For a strict inequality of two resulting expressions use a positive
slack. All newly introduced values are uniquely determined. Integer
coefficients require only addition and doubling after clearing
denominators. This proves the claim over ordered fields.

For the local scheme assertion write the marginal equations as
$\pi_{XY}=\pi_X\pi_Y$ and its two analogues, with total mass one.
On the positive locus all cell masses of $(X,Y)$ are units in
the local ring. Eliminating them first leaves the conditional
means at the stars. The deductions of uniformity use division by
positive marginal masses and by integers. The sign tests, row
equations at the stars and normalizations are linear eliminations
with unit pivots. The two product equations above eliminate $t$
and then give $z=xy$ after multiplication by the unit $1+y$.
All remaining auxiliary equations define graphs of regular functions
in these local rings. Conversely the displayed formulas satisfy
the original polynomial equations identically. Thus the maps give
inverse local ring maps, retaining nilpotents.
\end{proof}

\begin{cor}[Prescribed support]\label{lawdecision}
With three variables, deciding whether a listed support admits
a positive pairwise independent law is complete for the existential
theory of the reals. Requiring rational probabilities instead gives
a problem equivalent to Hilbert's tenth problem over $\mathbb Q$.
Both statements hold with at most two allowed third values per
first pair and all pair projections full. With two variables a
positive independent law exists precisely on rectangular supports.
\end{cor}
\begin{proof}
The equations give membership directly. Over the reals, feasibility
of polynomial equations already suffices for hardness. A nonnegative
quantity can be represented by a square, strict positivity by an
inverse square, and nonvanishing by an inverse. After pushing
negations to the atoms, use sums of squares for conjunctions and
products for disjunctions, with fresh existential variables.
Arithmetic circuits keep this polynomial in size. Each circuit
gate costs a bounded number of pairs, tests and arrays above.
The choice of $r$ and the size of the support are polynomial as
well. In the rational case the construction preserves rational
points, and rational positivity in the reverse direction is expressed
by a sum of four rational squares with nonzero sum, by clearing
denominators and using Lagrange's theorem. For two variables the
support is the product of the marginal supports.
\end{proof}

The sparseness in the theorem can be made precise. The cells
allowing a choice of sign form a matching, since the arrangements
use fresh rows and columns and the stars lie on diagonals. If
there is \emph{no} choice anywhere, a different description applies
to positive laws. Write $Z=f(X,Y)$ on the full rectangle. With
$m,n$ the positive marginal vectors of $X,Y$, the independence
conditions ask that the image of $n$ under $f(i,\cdot)$ be the same
for all $i$, and the image of $m$ under $f(\cdot,j)$ be the same
for all $j$. These two requirements are sufficient since the common
images both equal the law of $Z$ under $m\otimes n$. The solution
set in marginal coordinates is a product of two relatively open
rational polytopes, or empty. In particular any feasible instance
then has a rational point.

\subsection{Fixing all seven entropies}

\begin{proof}[Proof of Theorem~\ref{lawfiber}]
Let $K$ be the desired compact set. Suppose first it is nonempty.
Use the construction just given with nonnegative slack variables
for weak inequalities. Require pairwise independence and uniformity
of $Z$. The two-array multiplication rule remains valid for
nonnegative inputs. All arithmetic entries are continuous functions
of the point $\xi\in K$ and are bounded. We have to exclude
spurious solutions at zero reference mass, then impose three more
scalar constraints without changing $K$.

Call the ratio assigned to a pair its weight in units of its
reference. For every pair of weight $w$ other than the reference and its direct
copies add a partner of weight
$C-w$ by setting the two masses to sum to $C$ times their reference.
Choose an integer $C$ larger than the maximum of $w$ on $K$,
using $C=1$ for column factors $y/(1+y)$. These are linear
equations on masses, implemented using copies of the reference.
For clarity, first allocate all pairs for arithmetic and arrays,
including separate copies for repeated terms, then add the partners.
Only additional copies of the reference are needed for the partner
equations. Thus the totals over pairs, in their respective units,
are constant integers $A,B$. The same will hold after the additions
below. Without dividing, the equations give
\[
                            2AP=2BQ=1 .
\]
Consequently the arithmetic applies even at boundary points, and
every column factor in an array lies in $[0,1]$.

Let $b(s)=-s\log_2 s-(1-s)\log_2(1-s)$, with zero terms omitted.
The only contributions to $H(Z\mid XY)$ come from stars. Each
array contributes $4PQ\,x b(y)/r^2$, from its four cells of
equal mass. Write $D_0(\xi)$ for the sum of $x b(y)$ over the
arrays above. Choose an integer $M>\max_K D_0$ and add a fresh
array with $x=M$, column factor $t$ and output $z$. Its row
weights are $M,M,z$, with partner $M-z$ for $z$. On the column
side include $t$ twice and a slack so that the three sum to $1$.
This allows precisely $0\le t\le1/2$ and gives $z=Mt$.
For a rational $d$ strictly between $\max_K D_0$ and $M$ prescribe
\[
        H(Z\mid XY)=\frac{4PQ}{r^2}d.
\]
This sets $D_0(\xi)+M b(t)=d$ and determines $t=t(\xi)$ uniquely
and continuously in $(0,1/2)$. The target uses the final values
of $P,Q,r$.

Finally add $N$ triples of row pairs with weights
\[
                            u,\quad u,\quad 2-2u .
\]
Equate the first two, impose the sum by two reference copies and
tie the first entries across triples. These are independent of
the arithmetic and give precisely $0\le u\le1$. Make the same
addition on the column side with a separate parameter $v$.
All new main cells use $D$, so these additions do not enter $D_0$.
Choose $r$ once all pairs and tests have been listed.

Let $\Phi_X(\xi)$ be the sum of $-w\log_2 w$ over the earlier row
pairs, counted once each, with $t=t(\xi)$, and similarly define
$\Phi_Y$. Additional reference copies contribute zero. Both functions
are continuous on $K$, independently of $N$. The row entropy is
\[
 H(X)=\log_2 r+\frac{r-1}{r}
       +\frac1r\left(\log_2(2A)+\frac{\Phi_X(\xi)+N f(u)}{A}\right),
 \qquad
 f(u)=-2u\log_2 u-(2-2u)\log_2(2-2u).
\]
The first two terms come from the uniform group index and its
binary splits outside the main group. The function $f$ is strictly
concave with $f(0)=-2$, $f(1)=0$. Each level in $(-2,0)$ has a
unique preimage. Take $2N$ larger than both oscillations of
$\Phi_X,\Phi_Y$. Since
\[
                 \max_K\Phi_X-2N < \min_K\Phi_X ,
\]
one can choose a rational target for $H(X)$ whose corresponding
value of $\Phi_X+Nf(u)$ lies strictly between these bounds.
This fixes $u$ uniquely for every $\xi$. The same choice for
$H(Y)$ fixes $v$.

Set $H(Z)=\log_2(2r)$, prescribe each pair entropy to be the
sum of the two single entropies and prescribe the triple entropy
to be $H(X)+H(Y)+4PQd/r^2$. This rational table forces all the
conditions used above, by the maximum entropy property and the
equality case of subadditivity. Decoding $\xi$ is continuous by
positivity of both reference masses. We thus have a continuous
bijection from a closed subset of a finite simplex onto $K$,
hence a homeomorphism. If $K$ is empty one can impose an inconsistent
linear sum test on reference copies. For a simplicial complex take
the simplex on its vertices and set the corresponding square-free
monomial equal to zero for every nonface.
\end{proof}

For a nonempty compact set given by equations alone, every law
in the constructed fibre can be taken positive on all of $\Omega$.
Indeed the representation by positive differences needs no
inequality slacks, the column factors are interior, all partner
bounds on row values can be strict and the three extra parameters
are interior. Thus the topology in this case persists even when
every available atom has mass bounded away from zero throughout
the fibre.

\subsection{A fixed ternary alphabet}

\begin{theorem}[Three values for the third reading]\label{lawternary}
In Theorems~\ref{lawfiber} and~\ref{lawarith}, one can replace
uniformity of $Z$ by the fixed distribution $(1/2,1/4,1/4)$ on
three values, keeping all other conclusions. The prescribed-support
reductions of Corollary~\ref{lawdecision} also admit this restriction.
Two values do not suffice for Theorem~\ref{lawarith}. In fact,
an isolated positive pairwise independent law with binary $Z$
is rational and has $Z$ determined by $X,Y$.
\end{theorem}

\begin{proof}
For binary $Z$ and a positive law write $S$ for the matrix of
conditional means of its sign given $X,Y$. With $p,q$ the two
marginal vectors, we need
\[
             S q=\lambda\one,\qquad S^T p=\lambda\one,
          \qquad \one^T q=\one^T p=1 .
\]
Even if the two systems are solved separately their values of
$\lambda$ coincide by evaluating $p^TSq$. Isolation requires
uniqueness in each linear system by positivity. Thus $S$ is square
by the two dimension inequalities, and both bordered systems are
invertible. If any entry of $S$ were interior to $[-1,1]$, it
could be varied and the two positive solutions would vary
continuously, contradicting isolation of the law. Hence $S$ is a
sign matrix and both solutions are rational. For instance the
singleton defined by $x^2=2,\ x>0$ cannot be realized in
Theorem~\ref{lawarith} with a binary third reading.

We give a replacement for the group construction. Each side has
$r=2s$ groups, now all of the same even size $m$, with one main
group on each side. Pad the two main groups with reference pairs
to reach this size, chosen congruent to $2$ modulo $4$. A regular
zero-one matrix $L$ of size $r$ and row and column sums $s$ specifies
the blocks. At zeros of $L$ the only allowed third value is $0$.
At ones use signs, including the previous arithmetic in the main
block. We require $L$ invertible, with the main block a one.

Here are matrices with an additional useful estimate. Take $s=n+1$
with $n$ a large power of four, and put
\[
             L=\begin{pmatrix}U-I&T\\ T&U-I\end{pmatrix}
\]
where $U$ is the all-ones matrix of order $s$ and $T$ is a cyclic
permutation matrix of order $s$. The sum and difference of the two
blocks are invertible. On constants their eigenvalues are $s$ and
$s-2$, and on the zero-sum space $-I\pm T$ are invertible since
$s$ is odd and $T$ is a single cycle. Choose the main row and
column in the first half at distinct indices.

Assign signs to the ones of the minor deleting the main row and
column, obtaining a matrix $W$ with
\begin{equation}\label{lawsmall}
                   \max_{a,b}|(W^{-1})_{ab}|=O(1/n).
\end{equation}
To see this, let $V$ be the tensor power of $U_4-2I_4$ of order
$n$, with $U_4$ all ones. Then $V^TV=nI$ and $V\one=\sqrt n\one$.
Start with the block diagonal matrix having blocks
\[
                     V,\qquad
               \begin{pmatrix} V&\one\\ \one^T&1\end{pmatrix}.
\]
The inverse has operator norm $O(n^{-1/2})$ and entries $O(n^{-1})$.
Indeed the second block has Schur complement $1-\sqrt n$, and
$V^{-1}\one=\one/\sqrt n$. In each diagonal block erase the
entries forbidden by $L$, at most one per row and column, and
insert the allowed off-diagonal entries with sign $+1$. The
perturbation has operator norm at most two. The inverse changes
by $O(n^{-1})$ in operator norm by the geometric series, proving
\eqref{lawsmall}. Use also an $m$ by $m$ sign matrix $C$ with
zero row and column sums and kernel spanned by $\one$. One choice
is twice the above zero-one construction of order $m$ minus the
all-ones matrix, using the odd integer $m/2\ge3$ in place of $s$.

On a nonmain row group $a$ and nonmain column group $b$ with
$L_{ab}=1$ put the sign block $W_{ab} C$. In the $s-1$ nonmain
column groups meeting the main row group at ones, put the tests
$u$ for the main row probabilities, each repeated identically
in all $m$ columns. Include each test together with its negative
in another group, repeating pairs of tests to fill the available
places. Use the analogous prescription for the other side.
Choose $n$ sufficiently large throughout. Every pair projection
is full by the test signs, the balanced blocks and the zeros of $L$.

Suppose all group masses are positive. The conditional probability
of a sign, given any positive row, equals the corresponding entry
of $L$ times the column group distribution, in matrix notation.
It must be independent of the row, so invertibility and regularity
force uniform column groups and sign probability $1/2$. Similarly
the row groups are uniform. For positive laws, a nonmain row
group with a zero in the main column of $L$ gives zero global
signed mean by averaging its conditional equations uniformly over
the rows, counting the third value $0$ as zero. Thus $Z$ has the
stated distribution.

Write $q_b$ for the conditional column vector in nonmain group
$b$. With zero global signed mean, the vector of row equations in
nonmain group $a$, multiplied by $r$, is
\begin{equation}\label{lawdummy}
                  \sum_b W_{ab} C q_b + c_a\one=0
\end{equation}
where $c_a$ is the test of the main column vector, or zero.
Averaging gives $c_a=0$. Inverting $W$ gives uniform $q_b$.
The transposed argument gives all other tests and uniform nonmain
row groups. In the main block the opposite tests cancel by the
group masses, leaving precisely the previous arithmetic equations.
This proves the positive-law assertion, including local rings since
all extra eliminations are linear with invertible rational matrices
after division by positive marginal masses. The first sufficiently
large power of four for invertibility and for fitting the tests
gives polynomial size.

We verify that even on the closed simplex the construction works,
since conditional equations are then lost on zero rows and columns.
In the proof of Theorem~\ref{lawfiber}, after fixing the arithmetic
and the entropy adjustments, take $m$ large by padding as above.
For both main groups the conditional entropy is then greater than
$\log_2 m-1/2$ uniformly over all the parameters. Indeed the finitely
many earlier weights are bounded, all new weights are $1$ and the
normalizing sum over individuals is $m+O(1)$. The same choice
of rational entropy targets therefore gives
\[
            H(X),H(Y)>\log_2(rm)-1/(2r)
\]
using $\log_2 m$ in place of the previous binary nonmain entropy.
The choice of $m$ precedes that of $r$. Set $H(Z)=3/2$ and use
the previous pair and triple entropy prescriptions. No whole group
can be missing since $\log_2((r-1)m)<\log_2(rm)-1/(2r)$. Hence
the group indices are uniform, and $H(Z)=3/2$ now forces equal
probabilities of the two signs.

For a conditional vector $w$ in any group write
$\delta(w)=\log_2 m-H(w)$. The sum over groups is less than $1/2$
on each side. With $m$ fixed, only $O_m(1)$ entries can be zero,
since a group with a zero costs at least $\log_2(m/(m-1))$.
Also, writing $e=\one/m$,
\[
       \sum_b \|q_b-e\|_2^2=O(1)
\]
by the second derivative bound for $x\log_2 x$, which gives
$\delta(w)\ge\|w-e\|_2^2/(2\ln 2)$. The left sides of
\eqref{lawdummy} vanish except on the missing rows. Each is
bounded coordinatewise by $O_m(\sqrt r)$ by Cauchy--Schwarz,
since $C e=0$ and $|c_a|\le1$. Project each group onto the
zero-sum space to remove $c_a\one$. Only $O_m(1)$ groups can
have nonzero residuals. Applying \eqref{lawsmall} thus gives
\[
                       \max_b\|C q_b\|_2=O_m(r^{-1/2}).
\]
The restriction of $C$ to the zero-sum space is invertible. For
large $r$ all nonmain column entries are therefore positive.
The transpose gives the same for nonmain rows. Now every equation
in \eqref{lawdummy} and its transpose holds, so the same deductions
as for positive laws apply outside the main block. Inside it the
earlier boundary argument applies unchanged. This proves the
assertion for the entire entropy fibre.
\end{proof}

\begin{cor}[One table and all subcomplexes]\label{lawsublattice}
Let $K$ be a finite simplicial complex. There are one finite set
$\Omega$, two fixed readings $X,Y$, one rational entropy table $h$
and a ternary reading $Z_L$ for each subcomplex $L\subseteq K$
such that a single homeomorphism from $|K|$ onto the fibre for
$Z_K$ carries each $|L|$ onto the fibre for $Z_L$ as a literal
subset of $\Delta(\Omega)$. Each such subset is obtained by
intersecting the original fibre with a coordinate face.
All the $Z_L$ can be made identical outside a set of fewer than
$\varepsilon|\Omega|$ atoms, for any $\varepsilon>0$.
\end{cor}

\begin{proof}
Use barycentric coordinates on $K$. For each subcomplex $L$ add
a nonnegative row weight $w_L$ equal to the sum of the square-free
monomials for its nonfaces, including the empty product for the
empty realization if needed. Thus $w_L=0$ precisely on $|L|$.
Use differences of positive weights to compute the polynomial,
and one linear equation to set the new weight equal to it.
Include the partners and entropy adjustments as before.

In the ternary construction reserve two nonmain column groups
meeting the main row group at ones. Give them the alternating
test $(1,-1)$ on every row pair and its negative. This repeats
a test already present. For $Z_L$ change the signs on the pair
for $w_L$ to $(1,1)$ and $(-1,-1)$ respectively. For $Z_K$ take
the original tests. Everything else, including the atoms over
each cell, is unchanged. The extra test imposes $w_L=0$. All
the preceding deductions hold since both opposite tests are
still used. At a solution the changed signs occur only on
zero-mass rows, so the law in the original simplex is unchanged.
Conversely those rows vanish on the indicated coordinate face.
The union of changed cells has size at most $2m$ times the number
of subcomplexes, whereas $|\Omega|\ge (rm)^2$ and $r$ can be
arbitrarily large.
\end{proof}

\section{The boundary between three and four flags}

We now determine the least number of flags for which the unrestricted
linear rank cones occur as exposed faces. The threshold concerns
geometry as well as inequalities. Through three flags the realization
spaces themselves are smooth. At four flags one can transport entire
subspace configurations, with their realization spaces and all their maps.

We shall distinguish three questions. Which numerical arrays can
occur? What geometry can their realizations have? How much
information survives in the linear maps between two realizations?
The answers change at different points.

For a box write $\mathcal P$ for its cone of normalized increasing
submodular functions. Let the realization space of an integer table
$f$ consist of flags of the prescribed ranks spanning the ambient space
of dimension $f(\mathrm{top})$, with chosen ambient coordinates. These
are locally closed rank strata in products of partial flag varieties.
We use sums of flags. Taking annihilators and reversing indices
converts their tables to dimensions of intersections. In the language
of permutation arrays, three complete flags have a classical
realizability theorem attributed to B.~Shapiro, M.~Shapiro and
A.~Vainshtein in the discussion of \cite{BV}. The unit-increment setting is that of the matricubes of Amini and
Gierczak \cite{AG}. Arbitrary step sizes are allowed here.

\begin{theorem}[Three flags]\label{threepure}
For any product of three finite chains and any field, the rank tables
are precisely the integral points of $\mathcal P$. The closed entropy
cone and all the closed rank cones on the box coincide with
$\mathcal P$. Every integral point has a smooth geometrically
irreducible stably rational realization space over every field.
If the third flag has increments at most one, the space is rational.
\end{theorem}

\begin{proof}
Write $f(i,j,k)$ for the proposed table and $D$ for its top entry.
Start by realizing $f(i,j,0)$ by two flags $A_i,B_j$ in a $D$-space,
using the rectangle decomposition with any unused coordinates
adjoined. We construct the third flag $C_k$ successively. At a step
work in the quotient by the preceding $C_{k-1}$. The images of the
first two flags admit a common adapted basis. Indeed append the
whole space to both, and in each intersection of two terms take a
complement of the sum of the two preceding intersections. Induction
over the grid gives a decomposition into blocks indexed by the pair
of first appearances $(a,b)$ of a basis element. A last index marks
absence from the original flag.

Let $u(i,j)=D-f(i,j,k-1)$ be the codimension of the sum of the two
images. Extend by zero along the new far edges. A block $(a,b)$
is absent precisely for $i<a,j<b$. Thus its multiplicity is
\[
 c_{ab}=u(a-1,b-1)-u(a,b-1)-u(a-1,b)+u(a,b).
\]
All multiplicities are nonnegative by submodularity and monotonicity,
including the far corner by the bound $D$. The required drop in
codimension is $\delta(i,j)=f(i,j,k)-f(i,j,k-1)$, nonnegative
and antitone in $i,j$ by submodularity. Extend it by zero as well.

For $1\le t\le\delta(0,0)$ in increasing order take the down-set
$I_t=\{(i,j):\delta(i,j)\ge t\}$. We claim that the successive
codimensions $u-\min(\delta,t)$ always have nonnegative block
multiplicities. At a given block write $x,y,z,w$ for the four values
of $\delta$ in the order used in the formula for $c_{ab}$, with
$x\ge y,z\ge w$. Subtracting $\ind_{I_t}$ increases the multiplicity
by one for $w<t\le\min(y,z)$, decreases it by one for
$\max(y,z)<t\le x$, and leaves it unchanged otherwise. Increases
precede decreases. Both endpoint multiplicities are nonnegative,
proving the claim.

To make this unit drop, choose a line supported on the blocks
$(i+1,j+1)$ for maximal $(i,j)\in I_t$, with a nonzero component
at each. These blocks are present since their multiplicities are
about to decrease. The line is outside the sum of the two flags at
precisely the cells of $I_t$. Quotient by this line, thereby increasing
the third flag by one dimension, and repeat. The rule works even
over the field of two elements. This proves the integral assertion.
The cone is rational polyhedral, and binary ranks are entropy tables
of linear functions of fair bits. The cone assertions follow.

Here are the geometric details. The initial pair with specified block
multiplicities is a single orbit, smooth, geometrically irreducible
and rational. Indeed the first flag varies in a flag variety and the
second in a fixed relative position, obtained by choosing the
induced flags on the successive quotients of the first and lifting
them by free matrix entries in echelon charts. Equivalently one uses
the common adapted bases above, divided by the invertible block
matrices preserving both flags. Such bases can be chosen locally by
Gaussian elimination, since all intersection dimensions are fixed.

For a unit step put $I=I_t$ and $M=\max I$. All admissible lines
in the current quotient have zero components outside the blocks
indexed by $I+(1,1)$, arbitrary components inside, and nonzero
components in every block of $M+(1,1)$. Indeed an outside component
would force an extra cell in $I$, and each maximal cell requires
its own component. Hence the step is locally a product with an open
subset of a projective space, smooth, geometrically irreducible
and rational. This describes the rank equations themselves, since
membership of a line in a fixed subspace is cut out by linear
equations. Quotient flags have constant relative position at each
stage, allowing adapted bases to be chosen locally again. This proves
the assertion when the third flag has unit steps.

For a step of size $d$ the canonical refinement with intermediate
values $f(i,j,k-1)+\min(\delta(i,j),t)$ is precisely the open subset
of the bundle of full refinements on which the intermediate maps
have maximal possible rank. Over every geometric point this open
subset is nonempty. For each fixed pair $(i,j)$ a generic $t$-plane
in the $d$-dimensional step projects with rank $\min(\delta(i,j),t)$,
and finitely many dense opens of a flag variety meet. Consequently
the refined realization space maps smoothly and surjectively onto
the original one. It is also birational to the original times a
product of full flag varieties, by local triviality of the bundle.
Smoothness descends under the smooth surjection, geometric
irreducibility descends by surjectivity and stable rationality
follows from rationality of the refined space.
\end{proof}

The proof even counts completions over $\mathbb F_q$ when the
third flag has unit increments. For each nonzero step, in the notation
of the proof, put $b_{ij}=c_{i+1,j+1}$ before the step. For each
starting pair the number of third flags is the product of
\[
 \frac{q^{\sum_{(i,j)\in I\setminus M}b_{ij}}}{q-1}
       \prod_{(i,j)\in M}(q^{b_{ij}}-1).
\]
In particular each factor depends only on the successive rank tables,
even though the partial configurations can have moduli.

\begin{cor}[Polynomial counting]\label{counts}
For any integral three-flag table the number of realizations in
fixed ambient coordinates over $\mathbb F_q$ is a polynomial in $q$
with integer coefficients. The same holds for completions of any
fixed first two flags of the prescribed ranks.
\end{cor}
\begin{proof}
For unit steps each factor above is polynomial since $M$ is nonempty.
For general steps sum over all admissible intermediate unit tables.
Every partial flag occurs with multiplicity the product over step
sizes $a$ of $\prod_{i=1}^a (1+q+\cdots+q^{i-1})$, the number of
refinements within the steps. This divisor is monic. After polynomial
division the remainder divided by the divisor is an integer tending
to zero at prime powers. Hence the remainder vanishes identically.
The starting pairs also have polynomial count. For a fixed first
flag choose the induced flags in its graded pieces with the block
dimensions $c_{ab}$, then choose lifts in echelon form. These give
Gaussian multinomials times a power of $q$. More explicitly, the
stabilizer of the pair consists of invertible diagonal blocks and
free entries from block $(a,b)$ to strictly smaller blocks in the
product order. Dividing the general linear group order by that of
this stabilizer gives a Gaussian multinomial times $q$ to the sum
of the products of block sizes over unordered incomparable pairs.
\end{proof}

\subsection{Removing the stabilization}

\begin{theorem}[Three flags over the integers]\label{cells}
Every nonempty rank stratum of three partial flags has a finite
stratification over $\Z$ by schemes
$\mathbb A^a\times\mathbf G_m^b$. Its fibre over any field is
rational, with no conditions on the sizes of the increments.
The same assertions hold for the third flag with a fixed adapted
pair. Consequently both counting polynomials of Corollary~\ref{counts}
have nonnegative integral coefficients in $q-1$.
\end{theorem}
\begin{proof}
We first treat unit steps of the third flag. Decompose the first
pair by ordinary echelon cells. For clarity, take the first flag
in its echelon cell with the basis change supplied by row reduction.
Relative to that basis extend the first flag to a complete coordinate
flag and split the second flag into echelon cells. In each cell
the pivots are fixed and the remaining entries are free. A triangular
basis change preserving the complete coordinate flag takes the
second flag to a coordinate flag. Thus each such piece has an
adapted basis varying regularly throughout the piece. The original
rank conditions select whole pieces.

At the line step in Theorem~\ref{threepure}, choose the first
nonzero coordinate in each maximal block, with fixed coordinate
orders. Normalize one such coordinate to one. The others are
units, and all remaining permitted entries are free or zero.
This describes a product of affine space and a split torus.
There is a regular change of basis on this whole piece preserving
the first pair and taking the line to the sum of distinguished
basis vectors in its maximal blocks. First act within each maximal
block by pivot operations. For each remaining component use a
dominating maximal block to subtract that component by a shear.
This preserves both flags because a vector in a block can be
altered by a vector with weakly earlier indices in both orders.
The resulting quotient pair is constant over $\Z$. It has an
integral adapted basis since its sums have constant ranks with
unit minors, and the successive quotient modules in the common
basis construction are free over $\Z$. This permits iteration without
any unresolved bundle factors.

For a larger third step from $C$ to $C'$ refine it \emph{canonically}
using the complete first flag $A_j$ fixed on the initial piece.
Use the successive subspaces
\[
                  C+(C'\cap A_j),\qquad 0\le j\le D .
\]
They have jumps at most one. Stratify by their dimensions and
all ranks of the resulting unit-step table against the complete
first flag and the second flag. Conversely such a refined stratum
with the prescribed jumps is a stratum of the original problem,
without any choices of intermediate subspaces. Indeed its designated
intermediate term $L$ contains $C$, lies in $C'$ and satisfies
$L+A_j=C+A_j$ by the table. Hence
$L\subset C'\cap(C+A_j)=C+(C'\cap A_j)$, with equality by rank.
Intersections and sums here are regular subbundles on the indicated
strata by the unit-minor test. Thus forgetting and inserting are
inverse as morphisms. The preceding construction applies with this
complete first flag, including when the original pair was fixed.

A finite stratification of a nonempty irreducible space has a dense open
piece. Geometric irreducibility was proved in Theorem~\ref{threepure},
also for fixed pairs by the same successive refinement argument.
The pieces give rationality, and each contributes
$q^a(q-1)^b$ to the count.
\end{proof}

\begin{cor}[Distributive lattices]\label{distrib}
On the ideal lattice of any finite poset of width at most three,
every integral normalized increasing submodular function is realized
over every field by assigning subspaces to the elements of the poset
and taking the dimension of their sum on each ideal. Hence the
closed entropy cone there is the Shannon cone.
\end{cor}
\begin{proof}
Partition the poset into at most three chains by Dilworth's theorem.
For a box reading $J$ consisting of a prefix in each chain,
let $d(J)$ be the ideal generated by those prefixes.
Then $d$ preserves unions and
$d(J\cap J')\subseteq d(J)\cap d(J')$. Thus $f\circ d$
is increasing and submodular. Apply Theorem~\ref{threepure} and
assign the corresponding flag term to each element of each chain.
Restricting to ideals gives the required ranks. Binary realizations
and rational approximation give the entropy assertion.
\end{proof}

Harremo\"es stated the Shannon conclusion in
\cite[Theorem~14]{Har15}. The integral realization over each
field and the geometry of the rank strata use the quotient construction
above.

\begin{theorem}[Four flags and all linear maps]\label{fourpure}
For every $n$ the unrestricted rank cone over each field is linearly
isomorphic to an exposed face of a four-flag cone. There is a common
integer retraction on finite ranks as well as on the closed cones.
Four is minimal.

More precisely, fix two words as in Theorem~\ref{face}. With
ambient spaces spanned by their entries, ordered $n$-tuples of
subspaces and the four-flag configurations on the exposed face
are equivalent categories. Maps on either side are linear maps
carrying each labelled subspace into its counterpart.
\end{theorem}
\begin{proof}
Let $B^1,B^2$ be the full readings of the two words and insert
$Y=B^1\cap B^2$. For any two readings $L^a\le B^a$ the enlarged
table is an integer linear function of the four-flag table, since
\[
 H(Y L^1 L^2)= I(B^1;B^2)+ H(L^1\mid B^2)+H(L^2\mid B^1).
\]
This holds because the two images in the quotient by $Y$ form a
direct sum. It also defines a map on closed cones by continuity.
In the section \eqref{section} the inserted intersection recovers
the original $Y$, so pulling back the supporting form of
Theorem~\ref{face} exposes precisely the four-flag copy. Dropping
the fifth flag and then inserting it by this rule is the identity on
that face. For the retraction choose the original full-list words
of Theorem~\ref{main} and compose with \eqref{map}. By
Theorem~\ref{threepure} three flags give a polyhedral cone,
whereas some unrestricted rank cone is nonpolyhedral by
\cite[Theorem~4]{ChenU}, using the rational rays through
$(1,t,t^2)$ for $t\in\mathbb Q$.

For the categorical assertion consider a single word on the face.
The end cuts in \eqref{cut} give
\[
 B=Y\oplus P_m=Y\oplus Q_1 .
\]
Here $Y\le B$ by the inserted intersection. Put $M=P_m$ and
write $Q_1$ as the graph of $A:M\to Y$. Denote the projection of
$Q_i$ to $M$ by $N_i$. All cuts in \eqref{cut} give
$M=P_i\oplus N_{i+1}$. Consequently
$M_i=P_i\cap N_i$ are the canonical successive summands, with
$P_i=\bigoplus_{j\le i}M_j$ and
$N_i=\bigoplus_{j\ge i}M_j$. We have
\[
 (P_i+Q_i)\cap Y=A(M_i).
\]
Its dimension is the singleton rank by \eqref{faceinv}, equal to
$\dim M_i$ by \eqref{tick} and the increment formula in the
proof of Theorem~\ref{face}. Thus $A|_{M_i}$ is an isomorphism onto
its image. Opposite occurrences of a letter give the same image. For the two singleton readings $L,D$, their images modulo $Y$ are
independent, so $(L+D)\cap Y=(L\cap Y)+(D\cap Y)$ and
\eqref{faceinv} gives the singleton dimension again. Every letter
occurs in both words, hence defines one intrinsic subspace $X_i$
of $Y$. The $X_i$ span $Y$ since each $B$ is generated by $P_m,Q_1$.

A map preserving the four flags preserves $Y$, each $P_i$ and each
$N_i=M\cap(Y+Q_i)$, hence each $M_i$. The graph forces its map on
each summand to be the restriction of the map on $Y$ transported
by $A|_{M_i}$. Conversely every map on $Y$ preserving the $X_i$
extends by these formulas, uniquely. The reconstruction and extension
are inverse and commute with composition.
\end{proof}

\section{What a fixed three-flag table can conceal}

Smoothness of a realization space says little about classification
under change of basis. In the next result even the entire set of
linear maps between configurations is prescribed.

\begin{theorem}[Pairs of operators in three flags]\label{wild}
Over every field there is a fully faithful additive functor from
finite-dimensional spaces with two endomorphisms to triples of flags
of lengths $5,5,1$. For each input dimension all outputs have one
and the same table of sum ranks. Thus even restricted to this table
the isomorphism problem includes simultaneous similarity of arbitrary
pairs of matrices of that size.
\end{theorem}
\begin{proof}
We first construct five pairwise complementary
subspaces that remember all intertwiners. For an input $(V,S,T)$
let $W$ be the sum of four copies of $\F^a\otimes V$. Choose four
matrices $K_i$ of size $a$ and a matrix $D_i$ for each $i$ as
follows. Over an infinite field take $a=1$ and distinct scalars
$K_i$ outside $\{0,1\}$. Over a finite field take companion matrices
of four different monic irreducibles of the same degree $a>1$,
with common first $a-1$ columns. Such degrees exist since the union
of proper subfields of the extension of prime degree $a$ is the base
field, leaving $(|\F|^a-|\F|)/a$ orbits of size $a$.
In either case put $D_i=K_i^2$, choosing the infinite-field scalars
also outside $\{-1\}$. Then $K_i,D_i,K_i-I,D_i-I,K_i-D_i$ are all
invertible.

On $W$ let $K$ be block diagonal with blocks $K_i\otimes I$.
Let $D$ be upper block triangular with diagonal $D_i\otimes I$,
identity first superdiagonal, blocks $I\otimes S,I\otimes T$
in positions $(1,3),(2,4)$, and zero in position $(1,4)$.
In $W\oplus W$ take the two axes and the graphs of $I,K,D$.
All pairs are complementary by the diagonal tests. A morphism to
a second such configuration is $L\oplus L$ by the first three
subspaces. Intertwining $K$ forces $L$ to be block diagonal by
coprimality. The identity blocks of $D$ force the four diagonal
blocks of $L$ to coincide. Each scalar matrix entry on the
multiplicity spaces, regarded as an $a$ by $a$ array, must commute
with every $K_i$. The common centralizer is scalar. Indeed the
difference of the first two companions has rank one, so a commuting
matrix preserves its image line. A nonzero vector on this line is
cyclic for $K_1$ by irreducibility, proving the assertion. The
case $a=1$ is immediate. Thus the common block is $I\otimes U$.
The two remaining equations are precisely $US=S'U$ and $UT=T'U$.

Finally apply the single word $12345$ to these five subspaces and
retain the ambient reading $Y$ as the third flag. The decomposition
$M_i=P_i\cap(Y+Q_i)$ in Theorem~\ref{fourpure} works for this one
word because $Y$ is marked. The same graph argument gives a unique
extension of every morphism. All letter ranks are fixed and all
sets of at least two distinct letters span $Y$, so \eqref{section}
fixes the entire table. All steps respect direct sums under the
canonical identifications.
\end{proof}

For the classical subspace problem see \cite{GP}. Pairwise complementarity here
removes even the ranks of differences of operators from the
observable data. The theorem explains why the three-flag cone
and the classification of its realizations have different behavior.

\begin{cor}[Four flags for sparse rank inequalities]\label{fourloss}
In the notation of \eqref{tests}, drop $Y$ and let $B^1=A_n B_1$,
$B^2=V_*$. Define
\[
 \hat h_S=I(B^1;V_S),\quad
 \hat a_{Sj}=I(U_{s_j};B^2\mid V_S),\quad
 \hat b_{Sj}=I(B^1;V_{S,j}\mid U_{s_j}V_{S,j-1}).
\]
For any four flags over a field there are subspaces $X_i$ in that
same space with
\[
 -\sum_j\hat b_{Sj}\le H(X_S)-\hat h_S
                 \le\sum_j\hat a_{Sj}
\]
simultaneously. Thus the universal inequality of Theorem~\ref{sparse}
for ranks is equivalent to
\[
 \sum_S\left(c_S\hat h_S+
  \sum_j\big((c_S)_+\hat a_{Sj}+(-c_S)_+\hat b_{Sj}\big)\right)\ge0
\]
on four flags. Only $O(n+N)$ readings are used.
\end{cor}
\begin{proof}
Take $X_i=U_i\cap B^2$. For $V\le B^2$ we have
$(U_i+V)\cap B^2=X_i+V$, so
$\hat a_{Sj}=H(X_{s_j}\mid V_S)$.
Since $X_S\le B^1$, subadditivity proves the upper bound.
For $W\le V\le B^2$ the same identity gives
$I(U_i;V\mid W)=I(X_i;V\mid W)$.
Use $V=V_{S,j},W=V_{S,j-1}$ and the chain rule to bound
$I(B^1;V\mid W)$ by $I(X_S;V\mid W)+\hat b_{Sj}$.
Summation proves the lower bound. On the graph construction of
Lemma~\ref{read} both errors vanish and $\hat h_S=H(X_S)$, giving
the converse.
\end{proof}

\section{Five complementary subspaces and arbitrary projective schemes}

Fix $k$ pairwise complementary $w$-planes $H_i$ in a $2w$-space $Y$.
On the Grassmannian of $2t$-planes consider the closed scheme
\[
 \mathcal B_t(H_1,\ldots,H_k)=
 \{Z\subset Y:\ \dim(Z\cap H_i)\ge t\quad(1\le i\le k)\}
\]
defined by the corresponding minors. Any two of the imposed
inequalities force equality in both, by complementarity.
Thus all conditions are of constant rank.

\begin{theorem}[Five complementary subspaces]\label{planes}
Over every field every projective scheme is isomorphic to
$\mathcal B_t(H_1,\ldots,H_5)$ for suitable $w,t$ and five pairwise
complementary subspaces. Five is least. With four such subspaces
every positive-dimensional instance over an algebraically closed
field contains a rational curve.

In particular, for three fixed flags of lengths $5,5,1$, the space of
ways of adjoining one subspace with a prescribed table of all sum
ranks can be any projective scheme. In this construction the ranks
depend only on $w,t$, even though the fixed flags can vary.
\end{theorem}

Quiver Grassmannian universality is due to earlier work including
Reineke \cite{Rei} and Hille \cite[Theorem~1.1]{Hil}. Ringel
\cite{Rin} proved universality for every wild acyclic quiver over
an algebraically closed field, in particular the star with five
incoming arrows. The result here fixes the half-dimension conditions,
requires pairwise complementarity and retains the scheme over its
field of definition. We give the
homogeneous coordinate construction to specify its scheme structure.
The issue here is to impose just one dimension, five mutually
complementary positions and no additional components, over the given
field.

\begin{proof}
Use the axes in $W\oplus W$ followed by the graphs of $I,K,D$.
The first two conditions give $Z=U\oplus U'$ for rank-$t$
subbundles of $W$. The third identifies them. The last two
are precisely $KU\subseteq U$ and $DU\subseteq U$. These arguments
hold over test schemes. Indeed constant rank gives locally split
kernels by an invertible minor, and an inclusion of subbundles of
the same rank is equality. We need
\[
                     K,\ D,\ K-I,\ D-I,\ D-K
            \quad\text{all invertible}.
\]

Write the given projective scheme as a closed subscheme of
$\mathbb P^n$ with homogeneous coordinate ring $R$. Use equations
of positive degrees at most $s$, with $s\ge2$. The empty scheme
can be defined by all the variables. Put $V_i=R_i^*$ for
$0\le i\le s$ and take the $n+1$ maps $V_i\to V_{i-1}$ dual to
multiplication by the variables. The scheme of lines $L_i\subset V_i$
carried into one another by all the maps is the given scheme.
Indeed $L_1$ gives the projective point. On a chart normalize its
coordinate $x_j$ to one. Inductively a generator in degree $i$
has evaluations on monomials $x_l m$ equal to $b_l x(m)$ where
$x(m)$ denotes evaluation at that point, by the preceding line.
Commuting $x_l$ past $x_j$ on $x_l x_j^{i-1}$ gives
$b_l=b_j x_l$. Hence $b_j$ is a unit locally and the line is the
evaluation line. Factoring through $R_i$ imposes all indicated
equations, also over nonreduced bases. Conversely evaluation gives
all these lines.

We encode the entire diagram by $K,D$. Choose an integer
$B>\max_i\dim V_i$, $B\ge2$, and put $m_i=2cB^i$ with
$c\ge n+2$. For each $i$ take $m_i$ copies of $\F^a\otimes V_i$,
called slots, and let $W$ be their direct sum. The integer $a$
is common to all the slots. On the slots of degree $i$ the
diagonal blocks of $K$ act on the first factor by
\[
          A_1,\ldots,A_{m_i/2},
          A_{m_i/2}^{-1},\ldots,A_1^{-1},
\]
with fresh choices for each degree. Use pairwise coprime irreducible
minimal polynomials across \emph{all} slots, none vanishing at zero
or one. Over infinite fields take $a=1$ and select distinct scalars
together with their inverses. Over finite fields use companion
matrices for the first half, in the convention of
Theorem~\ref{wild}. There are enough reciprocal pairs in any
sufficiently large odd prime degree $a$. An element of that degree
cannot be conjugate to its inverse, since inversion would induce an
involution on an odd Frobenius orbit, commuting with the cyclic action.
The orbit count in Theorem~\ref{wild} applies.

The diagonal degree blocks of $D$ shift each slot to the next by the
identity, closing the cycle from last to first by $A_1\otimes I$.
For each arrow $V_i\to V_{i-1}$ insert that map tensored with the
identity in a separate off-diagonal slot position from degree $i$
to degree $i-1$. There are enough positions for all parallel arrows.
These blocks are strictly triangular by degree. On a cycle the
shift is invertible and has no fixed vectors, since $A_1-I$ is
invertible. For the shift minus $K$ the kernel equations are
$x_{j-1}=K_j x_j$ for $2\le j\le m_i$ and
$A_1 x_{m_i}=K_1x_1$, suppressing identity factors. The ordered product
$K_1\cdots K_{m_i}$ on the first factor is the identity, so this
kernel too vanishes. This verifies all five invertibilities.

An invariant subbundle splits by slots, using the polynomial
idempotents in $K$ from the Chinese remainder theorem. The blocks
of $D$ act individually between the corresponding summands by
projection. In each degree the identities and the invertible closing
arrow force equal ranks and identical subbundles around the cycle.
The common subbundle is invariant under the full matrix algebra on
$\F^a$. For $a>1$ the first two companions generate that algebra:
their difference is a nonzero rank-one matrix $uv^T$ and the products
$A_1^j uv^T A_1^l$ span the matrix algebra by irreducibility of
$A_1$ and its transpose. For $a=1$ this is immediate. Matrix units
therefore give the common subbundle as $\F^a\otimes L_i$ for some
subbundle $L_i\subset V_i$. The off-diagonal blocks impose precisely
the original arrow conditions. With
\[
                            t=a\sum_{i=0}^s m_i
\]
the rank equation becomes
$\sum_i B^i\operatorname{rank} L_i=\sum_i B^i$.
Uniqueness of base-$B$ digits forces every rank to be one.
For an empty input one may include a further isolated degree $s+1$
with $V_{s+1}=\F$, its own cycle of $2cB^{s+1}$ slots and no
arrows to other degrees. Keep $t$ unchanged. This ensures $t\le\dim W$
while the extra digit forces rank zero there.
The splittings and reconstructions commute with base change, so the
identification is scheme-theoretic.

For four subspaces the same normalization leaves one operator.
Over an algebraically closed field decompose it into Jordan blocks.
There are only finitely many invariant subspaces fixed under all
independent scalar multiplications of the blocks, since such a
subspace splits by blocks and in a single block there is just one
choice per dimension. A positive-dimensional scheme thus has a
point moved by scaling one block. Its orbit closure is a rational
curve, as is seen directly in Pl\"ucker coordinates by grouping
coordinates by their scaling powers. A smooth elliptic curve is
excluded. For fewer conditions the same argument uses the two
axes and the product of ordinary Grassmannians, or a single diagonal
copy of a Grassmannian for three conditions. With just one condition
the usual Schubert variety is rational whenever nonempty, by
row reduction.

Finally use the single word $12345$ on the five $H_i$ and the flag
marking $Y$, as in Theorem~\ref{wild}. Require the fourth subspace
$Z$ to have dimension $2t$ and lie in $Y$. The intersection of $Y$
with a word reading is zero for a gap, $H_i$ for a singleton and
$Y$ for any longer interval. Thus prescribing all sum ranks with
$Z$ imposes just the five displayed intersection conditions. Indeed
the map from $Z$ to the quotient by a fixed reading factors through
the quotient of $Y$ by its indicated intersection, followed by a
split injection. This identifies the minor ideals as well.
\end{proof}

\section{Complete flags and representability}
\begin{cor}[Realization spaces]\label{realspace}
Every spanning subspace rank realization space occurs, up to smooth
surjections in both directions from a common space, among realization
spaces of four complete flags. The comparison preserves stable
birational type.
\end{cor}
\begin{proof}
For the four partial flags of Theorem~\ref{fourpure}, mark bases of
$Y$ and of all the $M_i$ in both words. The resulting frame bundle
over the flag stratum is also isomorphic to the original subspace
realization space with frames on every occurrence of $X_i$ and a
free invertible ambient matrix. Indeed the framed decomposition and
the matrices of $A|_{M_i}$ give precisely these data, with inverse by
the graph construction. Both directions are regular by the fixed
ranks and local adapted bases. Both projections are locally trivial
with fibers products of general linear groups. To complete the flags,
append the ambient space to each and refine one flag at a time by
the generic rule of Theorem~\ref{threepure}. The proof that this
refinement is a nonempty relative open in the bundle of refinements
uses only finitely many other readings and applies to any number
of flags. Pull back the common frame space along these smooth
surjections to obtain the claimed comparison.
\end{proof}

\begin{theorem}[Matroids in complete flags over every field]\label{complete4}
For every labelled loopless matroid $M$ there is a single table
of ranks of sums of four complete flags which is realizable over
precisely the fields representing $M$. Over each such field the
realizations, up to linear isomorphism, are in bijection with spanning
labelled arrangements of lines representing $M$, up to linear
isomorphism. Even the automorphism groups agree. If the ground set
has size $n$ and rank $r$, the ambient dimension may be taken to be
$m_1+m_2+r$ for any pair of words in \eqref{cover} containing all
letters in each word.
\end{theorem}
\begin{proof}
For ranks of lines every step in the four partial flags has dimension
one. Choose a basis $b_1,\ldots,b_r$ in the matroid. For either of
the flags of word $a$ continue past its end $L$ by adding
\[
 Z_j=\sum_{i=1}^j X_{b_i}\quad(1\le j\le r)
\]
and then, after reaching $B^a$, by adding the prefixes $P_t$ of
the opposite word. This is a full flag since the opposite prefixes
are disjoint from $B^a$. The numerical table is specified without
using a representation. Until the second stage retain the touched
positions in \eqref{section}, adjoining to the doubly read letters
the longest basis prefix invoked by the four readings. During the
second stage include the full matroid rank and count all touched
positions, also counting those touched by the additional opposite
prefixes. This gives the sum ranks by projection onto the independent
mask spaces.

Conversely in a realization of the complete table, restriction to
the partial flags gives the exposed copy. If the given matroid was
not assumed representable, the same conclusion follows because the
supporting equalities are formal identities on the table and the
inverse \eqref{faceinv} returns the given rank function. The recovered
$X_i$ are lines representing $M$. Each first-stage extension $L'$
lies in $B^a$ by its prescribed rank upon adjoining the other end
in the same word. Hence $L'=L+(Y\cap L')$ with $\dim(Y\cap L')=j$.
Its intersection with the opposite singleton reading of each $b_i$,
$i\le j$, has dimension one by the prescribed rank. Since that
intersection lies in $Y$, it is $X_{b_i}$. Thus $Y\cap L'=Z_j$.
Each second-stage extension contains $B^a$ and the designated opposite
prefix by the prescribed ranks and hence is their sum. The completion
is forced over every field and preserved by all the maps in
Theorem~\ref{fourpure}.
\end{proof}

In particular over $\mathbb F_q$, if $N_M(q)$ counts the spanning
line configurations in a fixed $r$-space, the number of these complete
flag configurations in the fixed $D=m_1+m_2+r$ dimensional space is
\[
             N_M(q)\frac{|\mathrm{GL}_D(\mathbb F_q)|}
                           {|\mathrm{GL}_r(\mathbb F_q)|}.
\]
Indeed the orbit sums have identical stabilizers term by term.
For three flags the successive line formula is field-independent
as a polynomial in $q$. Four complete flags already distinguish
individual characteristics, by using the seven nonzero binary triples
as the Fano matroid.

To see the characteristic constraint, take the three basis points
to the coordinate points in the projective plane. The seventh point,
off their three sides, may be scaled to $(1,1,1)$. Joining it to
each basis point and intersecting with the opposite side forces the
three other points to be
$(1,1,0),(1,0,1),(0,1,1)$. Their required dependence is equivalent
to $2=0$. Conversely the binary representation works in that
characteristic.

\begin{cor}[Recognition]\label{recog4}
Deciding whether a prescribed table is realized by sums of four
complete real flags is complete for the existential theory of the
reals. For three complete flags monotonicity, normalization,
submodularity and the prescribed one-coordinate dimensions suffice.
\end{cor}
\begin{proof}
Kim, de Mesmay and Miltzow \cite{KMM} prove hardness of real
representability already for rank-three matroids. Delete loops.
In Theorem~\ref{complete4} use a first word with every singleton
and a second word listing all pairs consecutively, so its length
is $n(n-1)$. The proof needs only the ranks of unions that are read.
In fact the decomposition into $M_i$ follows from the cut equalities,
and the dimensions of $(L+D)\cap Y$ for opposite singleton readings
follow directly from the displayed table. Thus the same subspaces
$X_i$ are recovered, and projecting to the private summands recovers
their ranks on every union that occurs. Every set of at most three
letters is such a union. These ranks and the total rank determine
the entire matroid, since all larger sets have their rank attained
on a subset of size at most three. Conversely the forward construction
always gives the specified table from a representation. The dimension
is $n^2+3$ and all entries can be computed in polynomial time.

For membership use a basis matrix for each flag and impose the
desired ranks on concatenations of prefixes. Rank at most $a$ is
expressed by a factorization through dimension $a$ and rank at
least $a$ by left and right matrix multipliers giving the identity
of size $a$. This uses polynomially many real variables and
equations. The three-flag assertion follows from
Theorem~\ref{threepure}, with the ambient dimension required to
equal the common length.
\end{proof}

\section{The singularity threshold for complete flags}

All the rank loci here carry their determinantal scheme structures
over $\Z$. For a matrix to have rank $s$ we impose the vanishing of
its $(s+1)$-minors on the open where the $s$-minors generate the unit
ideal. Locally the matrix is equivalent to an identity block and a
zero block, also over nonreduced bases. Thus image, kernel and cokernel
are locally free and their formation commutes with base change.

\begin{theorem}[Four complete flags and singularities]\label{murphy}
For any finite-type $\Z$-algebra $R$ there is a sum-rank table of
four complete flags whose realization scheme admits a smooth
surjection to $\operatorname{Spec}R$. In particular every singularity
type of finite type over $\Z$ occurs up to smooth equivalence, including
nonreduced structure. For three flags all the nonempty strata are
smooth over $\Z$.
\end{theorem}

\begin{proof}
For a labelled loopless matroid of rank $r$ let $X$ denote the scheme
of its spanning configurations of lines in a fixed $r$-space and $F$
the complete flag scheme of Theorem~\ref{complete4}. Let $Y$ be the
rank $r$ intersection bundle on $F$. There is a natural isomorphism
\begin{equation}\label{scheme}
 \operatorname{Fr}_F(Y)\ \simeq\
 \operatorname{Isom}_X\big(\mathcal O^r\oplus
       \textstyle\bigoplus_{p} X_{w_p},\,\mathcal O^D\big)
\end{equation}
where $p$ runs over all occurrences in the two words and $X_i$ is
the tautological line for label $i$. On the right the isomorphism is
a variable frame of the whole indicated bundle, in the direction
shown.

Here are details ensuring that \eqref{scheme} preserves the equations.
Work locally over an arbitrary base. The full readings have prescribed
sum rank so $Y$ is a subbundle, and $B^1/Y,B^2/Y$ are complementary.
For a reading $L$ in the first word the rank of its projection modulo
$Y$ is prescribed by the rank of $L+B^2$, since this projection lies
in the first summand. Similarly for the second word. The cuts give
isomorphisms $P_i\oplus Q_{i+1}\to B^a/Y$ by the same calculation.
Hence all the graph splittings of Theorem~\ref{fourpure} are bundle
splittings. After projection, a join of readings in opposite words
has independent image blocks. Eliminating their pivots leaves
precisely the maps of the overlapping summands into $Y$.
The required rank of the join therefore prescribes the determinantal
rank of the sum of these maps. In particular each singleton yields a
line subbundle and two opposite occurrences give a sum of rank one.
Such lines coincide as subbundles, since containment follows by
eliminating a unit entry in either one. This recovers one line per
label with all the prescribed rank equations. The containments
forcing the final steps in Theorem~\ref{complete4} are likewise
determinantal, hence valid over the base. The framed reconstruction
has the displayed graph construction as its inverse. This proves
\eqref{scheme} functorially. Both projections from this common scheme
are smooth and surjective.

Use the scheme version of Mn\"ev universality in
\cite[Theorem~5.3]{Cart}. Its rank-three matroid has projective
realization space an open of
$\mathbb A^N\times\operatorname{Spec}R$ surjecting onto
$\operatorname{Spec}R$. The passage from $X$ to that realization space
is smooth and surjective. Indeed one fixes a projective frame in the
construction, with changes of frame given by $\mathrm{PGL}_3$.
Equivalently, fix three independent labelled points as coordinate
points. The residual diagonal scalings are removed by normalizing
nonzero coordinate ratios along a spanning tree on the three
coordinate indices, joining indices co-occurring in a point.
The supports are fixed by the matroid and the graph is connected by
freeness of the projective action. Thus normalization uses units only.

The composite to $\operatorname{Spec}R$ is invariant under changes of
the frame of $Y$, and hence descends to $F$ by local trivializations.
Smoothness and surjectivity descend along the frame bundle. The
three-flag proof works over $\Z$ as well. Its open refinements are
surjective on geometric points, and all local splittings used there
are available over the constant-rank base.
\end{proof}

For example taking $R=\Z[t]/(t^m)$ gives strata with nilpotents of
arbitrary order. The construction preserves the order by faithful
flatness. The universality in this argument comes from the matroid
theorem. The threshold at four concerns the number of flags when
the ambient dimension is allowed to grow. This differs from the
fixed ambient dimension and unbounded number of flags in the discussion
of permutation array schemes in \cite{BV}.

\begin{prop}[Length of a rank-three encoding]\label{short}
For rank three the ambient dimension in Theorem~\ref{complete4}
can be taken to be $n^2/4+O(n)$, including the scheme assertion.
The leading coefficient is optimal among two words required to read
all triples as unions of interval letter sets.
\end{prop}
\begin{proof}
Use one word listing all letters. Split the letters into two parts
as equal as possible. In the other word list consecutive pairs along
a walk covering the complete graph on each part. A graph on $a$
letters needs at most $\binom a2+O(a)$ positions, by doubling a
matching when $a$ is even and using an Euler tour. Include a lone
vertex by itself. Each triple has a pair in one part. Every pair
can also be read using two singletons. These ranks suffice even
scheme-theoretically. In a rank-three bundle any required rank-$s$
minor condition for a larger subset follows from the conditions on
its subsets of size at most three, since each minor uses only its own
columns. The proof of Theorem~\ref{complete4} now applies.

Conversely put $m=m_1+m_2$. At most $m$ distinct pairs and at most
$m$ distinct triples occur as interval letter sets, since a left
endpoint contributes at most one set of each size. In the graph of
pairs absent from both words every triangle must be read as a whole
interval in one word. For $e$ edges this graph has at least
$(4e^2/n-ne)/3$ triangles, by summing the lower bound
$\deg u+\deg v-n$ for common neighbors over the edges and applying
Cauchy--Schwarz. Thus $e\le n^2/4+O(n)$ if $m=O(n^2)$.
Since $m\ge\binom n2-e$, this proves the lower bound.
\end{proof}

\section{Recovering an affine scheme from four complete flags}

There is a second arithmetic statement when one prescribes only
some of the entries of a rank table. The difference is that all
coordinates of the input scheme can be recovered with no auxiliary
open set. The arithmetic in the projective plane is classical.
Belkale and Brosnan \cite[Theorem~10.1 and Remark~10.2]{BB} use
partially prescribed ranks in their theorem on matroid representation
spaces. Here the frame and every extra flag step will be determined
up to a single projective transformation.

\begin{theorem}[Four complete flags modulo projectivities]\label{affine}
For every affine scheme $X$ of finite type over $\Z$ one can
prescribe selected sum ranks of four complete flags of a common
dimension $D$ so that their entire realization scheme is
\[
                           \mathrm{PGL}_D\times X
\]
equivariantly over $\Z$, with translation on the first factor.
For equations presented by an arithmetic circuit over $0,1,+,-,\times$,
both $D$ and the number of prescribed entries can be taken linear
in the size of the presentation, including inputs and equations.
In particular, a finite set $\mathcal F$ of full four-flag tables
of one size satisfies
\[
 \sum_{f\in\mathcal F} [\mathcal R_f]=[\mathrm{PGL}_D]\,[X],
 \qquad
 \sum_{f\in\mathcal F}\#\mathcal R_f(\mathbb F_q)
              =|\mathrm{PGL}_D(\mathbb F_q)|\,\#X(\mathbb F_q)
\]
where $\mathcal R_f$ is the realization stratum and brackets are
classes with the scissor relation in the Grothendieck ring of varieties
over $\Z$.
\end{theorem}

\begin{proof}
Choose a projective frame of four labels, imposing rank three on
every triple. Normalize it in the order
\[
        H=[1:0:0],\quad V=[0:1:0],\quad O=[0:0:1],
                     \quad P=[1:1:1].
\]
A free input is a point $[x:0:1]$, imposed by collinearity with
$O,H$ and independence with $H,V$. We specify the rest of the
arithmetic to ensure validity in all characteristics, even when
computed points coincide. Require collinearity with the two defining
points for each line in an intersection. All defining pairs below
have rank two and each intersection is transverse over $\Z$ after
the preceding substitutions.

In the affine chart obtain $E=(1,0)$ and $F=(0,1)$ by the vertical
and horizontal projections of $P$ to the axes. Let
$J=[1:-1:0]$ be the direction of $EF$. Transfer $y$ to $(0,y)$
by projecting along $J$. Vertical and horizontal lines give $(x,y)$,
whose projection along $J$ to the first axis gives $x+y$.
For multiplication the direction of the line from $F$ to $(x,0)$ is $[x:-1:0]$.
The line in this direction through $(0,y)$ gives $(xy,0)$ on
the first axis. To subtract, obtain $-1$ as a free input whose
sum with one is required to be zero. Impose any equality by rank
one on the pair. Each intersection just described solves linear
equations with a unit pivot in a fixed chart. In particular none
requires division by an input, a difference of inputs, or an integer
other than a unit. Each resulting label has a specified coordinate
equal to one after a possible change of sign. Thus over the normalized
frame the scheme of configurations is $X$, with every labelled line
trivialized. This proves the assertion on test rings, including rings
with nilpotents.

We detail how to prescribe the table without testing any unneeded
incidence. Use the first word listing every label once and the
second listing them all followed by a two-letter block for one
chosen pair of each required triple. Use the notation of
Theorem~\ref{complete4} with $D=m_1+m_2+3$. For word $a$ prescribe
$\dim B^a=m_a+3$ and $\dim(B^1+B^2)=D$. For each cut $G_i$
require that its sum with the other full word has dimension $D$.
Thus $Y=B^1\cap B^2$ has rank three and the two cut summands
map isomorphically from their external direct sum to $B^a/Y$.
For every singleton reading impose dimension $m_a+1$.
The graph splitting of Theorem~\ref{fourpure} now identifies its
intersection with $Y$ as a line. To identify opposite occurrences
of a label, require the sum of their two singleton readings to
have dimension $m_1+m_2+1$. This is enough even over rings, by the
elimination in \eqref{scheme}. Only one comparison per occurrence
in the second word is needed.

Read each required pair by two opposite singletons and each triple
by the chosen block and the opposite singleton. The imposed ranks
are $m_1+m_2$ plus the specified rank of the labels, since both
intervals include a full cut. Complete the four flags by the
basis $H,V,O$ as in Theorem~\ref{complete4}. In the first stage
impose containment in the full word and intersection dimension one
with the opposite singleton reading of each already added basis
label. In the second stage require containment of the designated
opposite prefix. These conditions are all sum ranks at box entries:
for containment use the rank of the larger subspace, and for
intersections subtract one from the sum of the two dimensions.
The preceding proof of forced completion shows these entries fix
every added step. Their number is linear.

For the product assertion use the normalized coordinates to construct
the flags in a fixed ambient space, using the specified generators
of the lines for all the graph isomorphisms. Conversely, locally
choose a basis of $Y$ normalizing the four frame points. Such a basis
exists by the four unit-minor conditions and is unique up to one
common scalar. The graph isomorphisms then determine bases of all
occurrence lines, with the very same scalar ambiguity. Together
these bases give a projective frame of the ambient space, since its
decomposition is $Y$ plus the two private sums. On overlaps the
projectivity and the recovered coordinates of $X$ agree. The local
formulas are regular by elimination at unit minors and are inverse
to change of frame applied to the normalized flags. This proves the
equivariant isomorphism over $\Z$. Stratify by all omitted ranks to
get both identities.
\end{proof}

For comparison, every partial prescription for three flags has
point counts polynomial in $q-1$ with nonnegative integral coefficients
by Theorem~\ref{cells}. Already $X=\operatorname{Spec}\mathbb F_p$
in Theorem~\ref{affine} shows the change at four. The full-table
singularity theorem and the partial-table product assertion concern
different levels of observation.

\section{Five leaves and disconnected independence}

Give each vertex of a tree a random variable and record the entropy
of each connected set. Optionally require that for every induced
subforest the tuples on its components be jointly independent.
For subspaces require the corresponding sums to be direct.

\begin{theorem}[Connected observations]\label{tree}
For each $n$ there is a tree of maximum degree three with five leaves
whose closed cone of connected observations maps by an integer matrix
onto $K(\HH_n)$. The same matrix works with or without the independence
requirement and for closed rank cones over every field.
The sparse equivalence in Theorem~\ref{sparse} holds on such a tree
with $O(n+N)$ vertices and $O(n+N)$ connected observations.
\end{theorem}
\begin{proof}
Take as core a path of three vertices. Attach two arms at each end
and one at the middle, of lengths given by the box. Observe the core
and the five prefixes and subtract the core entropy. Conditioning
on the core gives a convex combination of flag tables, or a quotient
space for ranks. This proves the universal inclusion after applying
$T$, and the forward implication for inequalities.

Conversely start with any flags. For each arm vertex $v$ use its flag
variable as payload, written as an element of a finite cyclic group of
log order $c_v$. Let $D_v$ consist of the whole core and the arm prefix
ending at $v$. On $D_v$ put a uniformly random list of group elements
with sum the payload, independently over $v$ given the payloads. At
each vertex keep all entries there. On a set $B$ of vertices the
entropy is
\begin{equation}\label{treeformula}
 \sum_v c_v\big(|B\cap D_v|-\one_{\{D_v\subseteq B\}}\big)
 + H(\text{payloads with }D_v\subseteq B).
\end{equation}
Indeed a proper sublist is uniform independently of all payloads,
whereas a complete list retains its sum and independent uniform entries.
For subspaces of dimension $c_v$ use $|D_v|-1$ fresh copies and the
image of the map taking a vector to itself in the payload space and
its negatives in the copies. A proper collection projects injectively
to the fresh coordinates, and the full collection has kernel the
payload space under that projection. This proves \eqref{treeformula}
also for ranks. Each completed $D_v$ is connected and contains the core.
Consequently completions occur in at most one component of $B$, giving
the required independence even for arbitrary induced subforests.

On the selected rooted observations the first sum in
\eqref{treeformula} is a constant plus univariate functions of the
prefix lengths. It disappears from all the statistics. The second
term is the input flag table. This proves the converse for inequalities
and lifts finite tables. To lift limits on the entropy side use
the typical restriction argument of Lemma~\ref{read} on the joint
flag law. The capacities can then be taken asymptotically equal
to the respective payload entropies after normalization. Thus the
closed cone contains the linear lift given by \eqref{treeformula}
with these capacities. Compose with $E$ to obtain surjectivity,
including at boundary points.
\end{proof}
For ranks one can use just four leaves, with two arms at each
endpoint of a single edge. Apply Corollary~\ref{fourloss} to the
quotient by the core. For the full cone use \eqref{map} with
$\hat h$ and the sum of the two kinds of errors in that corollary,
as in the proof of Theorem~\ref{main}. Each new statistic annihilates
the univariate terms in \eqref{treeformula}, since even conditionally
the two arguments are on disjoint pairs of flags. The lift therefore
works unchanged, including independence on disconnected observations.

\section{Consequences and the number of flags}
\begin{cor}[Fixed observations]\label{chen}
For some fixed five flags, with fixed lengths, universal validity of
an integer linear entropy inequality on the box is co-recursively
enumerable complete. This also holds for connected observations on
one fixed subcubic five-leaf tree with the independence requirement.
For each $d$ one can fix a box and such a tree so that the conic
hull of every computably enumerable subset of $\mathbb Q^d$ is an
integer linear image of their respective closed entropy cones.
For each observation model the same matrix realizes that target
over every field on the closed rank cone.
\end{cor}
\begin{proof}
Compose the fixed-dimensional reduction of Chen
\cite[Theorem~2]{Chen} with \eqref{map} or Theorem~\ref{tree}.
Invalidity on the box is semidecidable by enumerating finite rational
laws on flag increments and approximating entropies until strict
violation. On the tree one may enumerate alphabet sizes and rational
open boxes of probabilities on which strict violation is certified by
continuity, using the computable modulus of $-x\log_2 x$ on $[0,1]$.
Decide whether the box meets the probability simplex with the finitely
many polynomial independence equations by real quantifier elimination.
This detects all strict violations. For the image assertion compose
the matrices of \cite[Theorem~4]{ChenU} with the surjections already
proved. The target consists of finite nonnegative combinations even
when this set is nonclosed.
\end{proof}

The reductions here concern the geometry of the observations. The
undecidability and unrestricted image results used in
Corollary~\ref{chen} are due to Chen. The exposed copy gives a second
way to transfer structure. For instance, every face of the unrestricted
cone occurs as a face of the flag cone by transitivity of faces.

\begin{question}\label{few}
Is every unrestricted closed entropy cone linearly isomorphic to an
exposed face of a four-flag entropy cone?
\end{question}

Theorems~\ref{main} and \ref{threepure} leave only four and five as
possible minima, using \cite[Theorem~4]{ChenU} for nonpolyhedrality.
An intersection on the linear side has dimension the mutual
information. For two random variables this identity for a common
function can fail even when each variable is a fair bit. A binary
symmetric channel with crossover strictly between zero and one half
has positive mutual information and full joint support, so every
common function is constant.

\end{document}